\documentclass[11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\usepackage[letterpaper,margin=0.88in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,graphicx}
\usepackage{txfonts,tgtermes}
\usepackage{microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{17385F}
\definecolor{sea}{HTML}{006E69}
\definecolor{rust}{HTML}{A24318}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={What one boundary patch determines in mixed elasticity and flow},
pdfauthor={Mark Gladden - Astra 6.3}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\T}{\mathsf T}
\newcommand{\Om}{\Omega}
\newcommand{\Ga}{\Gamma}
\newcommand{\A}{\mathcal A}
\newcommand{\G}{\mathcal G}
\newcommand{\LL}{\mathcal L}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cM}{\mathcal M}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\dual}[2]{\langle #1,#2\rangle}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sym}{\operatorname{sym}}

\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\pa}{\partial}
\newcommand{\grad}{\nabla}

\newcommand{\compact}{\Subset}
\title{What one boundary patch determines\\in mixed elasticity and flow}
\author{Mark Gladden - Astra 6.3\\[3pt]\small\href{https://eqp.ai}{EQP.ai research laboratory}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
At a regular parameter on a smooth three-dimensional body, we characterize equality of the ordered displacement- or velocity-to-traction maps with both arguments supported in any one open boundary patch. We allow any zero set of the smooth nonnegative compliance. The same drift acts on each component, and the real matrix potential is arbitrary. The only ambiguity is a positive rescaling whose gradient is confined to a particular compliance level. This gives uniqueness of both static Lam\'e moduli and, for incompressible flow, of viscosity, drift and potential with pressure taken modulo constants. We prove the result by continuing a Green tensor in two variables and showing that a local relation initially involving first derivatives must reduce to equality of values. For a Kelvin--Voigt law we prove sharp worst-case counts of five, four and two prescribed positive Laplace rates as inertia and then drag are restricted to scalar matrices. Under coercive damping we also construct a fixed passive load with one distributed auxiliary field and 24 fixed spatial profiles. A single scalar record on a prescribed bounded interval after a pulse determines the ordered maps on the instrumented disk at all positive rates. All data are exact.
\end{abstract}

\section{The boundary problem and its ambiguity}\label{sec:intro}
A prescribed displacement on a small part of a surface produces a vector of forces there. In a moving fluid, interchanging the displacement pattern and the pattern against which the force is tested can change the response. We retain that order. A second distinction concerns pressure. A medium that permits compression somewhere in its interior can accept a net flux through the patch, even when the material immediately under the patch is incompressible.

Let $\Om\subset\R^3$ be a known bounded connected domain with smooth boundary, $\nu$ its exterior normal, and $\Ga\subset\pa\Om$ any nonempty relatively open set. Write $(\grad u)_{ij}=\pa_j u_i$, $e(u)=\sym\grad u$. All coefficients are real and smooth up to the boundary, with
\[
 m>0,\qquad 0\le d<3,\qquad B\in\R^3,\qquad V\in\R^{3\times3}
\]
pointwise on the closure. There is no symmetry requirement on $V$. Our stress, momentum equation and scalar constraint are
\begin{equation}\label{eq:body}
 T=2m e(u)-m(\dv u)I+\beta I,\qquad
 \dv T+(B\cdot\grad)u+Vu=0,\qquad \dv u=(d/m)\beta .
\end{equation}
We assume regularity at the parameter in question, meaning that the nullspace on $H^1_0(\Om)^3\times L^2(\Om)$ is trivial except for $(0,\text{constant})$ if $d\equiv0$. We call the latter regime purely incompressible. The pressure in the usual fluid convention is then $-\beta$. On $\{d>0\}$ the Lam\'e coefficients are $\mu=m$ and $\lambda=m/d-m$. In particular $d<3$ is the positive bulk modulus condition there.

The data consist of the input space and the ordered pairing
\begin{equation}\label{eq:obs}
 \dual{\Lambda g}{h}=\int_\Ga h^\T T(u,\beta)\nu\,\dd S,\qquad
 u|_{\pa\Om}=g,\qquad g,h\in C_c^\infty(\Ga;\R^3)
\end{equation}
with zero extension and, only if $d\equiv0$, the restriction
$F(g)=F(h)=0$, where $F(g)=\int_\Ga g\cdot\nu\,\dd S$.
Thus one total flux is removed, even on a disconnected patch. Traction then belongs to a quotient by the single line $\R\nu$. We complexify pairings bilinearly and use conjugated tests in norm estimates.

Put
\begin{equation}\label{eq:inv}
\begin{split}
 \phi&=\tfrac12\log m,\qquad g_m=\grad\phi,\qquad
 b=(2d-1)g_m,\qquad a=B/m,\\
 H&=-2\grad^2\phi+(4d-4)g_m g_m^\T
 -(\Delta\phi+|g_m|^2+a\cdot g_m)I+V/m .
\end{split}
\end{equation}
For a scalar weight $c$ set $\LL_c f=2e(c\grad f)+\dv(c\grad f)I$.

\begin{theorem}[One open patch]\label{th:patch}
Two regular systems \eqref{eq:body} have the same data precisely when the first jets of $m$ agree on $\Ga$ and $(d,b,a,H)$ agree in $\Om$. Equivalently, $d_2=d_1=d$ and for some smooth $f>0$ on $\bar\Om$,
\begin{equation}\label{eq:gauge}
\begin{gathered}
 f=1,\quad \grad f=0\quad\text{on }\Ga,\qquad (2d-1)\grad f=0\quad\text{in }\Om,\\
 m_2=f^2m_1,\quad B_2=f^2B_1,\quad
 V_2=f^2V_1+f\LL_{m_1} f+f(B_1\cdot\grad f)I .
\end{gathered}
\end{equation}
No geometric or finite-order vanishing assumption is made on the zero set of $d$.
\end{theorem}

The exceptional level is $d=1/2$, or $\lambda=\mu$ in the elastic region. A change in $f$ can take place across a shell at this level and leave a different constant throughout its core. It is the gradient of the rescaling that is restricted. Section~\ref{sec:rigid} gives the consequences for static materials, matrix density and steady flow.

Two further questions concern how much of \eqref{eq:obs} is needed. In Theorem~\ref{th:rates} we vary a positive real Laplace parameter. We determine the entire equivalence class for a graded viscoelastic law from finitely many complete maps and construct positive materials showing sharpness. In Theorem~\ref{th:device} we instead fix an apparatus and observe a single function of time. Two opposite steady rotations show why a directional coupling matters. The experiment uses a continuum of spatial degrees of freedom on a disk, known timing and exact continuous observation. We give no stability bound.

\subsection{Antecedents and strategy}
For static elasticity, Imanuvilov, Uhlmann and Yamamoto \cite[Theorem 0.1 and (0.9)--(0.15)]{iuy} treated an arbitrary observed part with constant shear and agreement of the other modulus on the hidden boundary. OpenAI \cite[Theorem 1.1]{elastic} proved full-boundary smooth uniqueness under the energy inequalities above. See also Diao and Durdiev \cite{dd} and the full-data reconstruction of Lin, Lin, Liu and Nakamura \cite[Theorem 1.1]{lin}. For the ratio $\kappa$ in \cite[(2.1), (2.6), (2.9)--(2.11)]{dd} one has $\kappa=1/(1+d)$. The factor $3\kappa-2$ there vanishes at exactly our exceptional level. With their $\ell=\log\mu=2\phi$, their matrix $V_\mu$ in (2.6) is the geometric part of $H$ at this level. For flow, compare the full Cauchy data viscosity theorem of Heck, Li and Wang \cite{hlw}, with first boundary jets prescribed, as stated in Liu \cite[Theorem 1.2, see also Theorem 1.4]{liu}. The local problem here also allows unknown lower terms.

Three constructions are especially close to the proof.
The scalar-principal enlargement follows the displacement--divergence tradition of Weck \cite{weck} and the compatibility identity of \cite[Lemma 3.1]{elastic}. In the finite-modulus case \cite[(3.1)--(3.4)]{elastic} adjoins the divergence itself. We use a pressure variable that remains regular at zero compliance. An enlarged solution has to satisfy an additional first-order equation. For example, with constant $m$, $d=B=V=0$, the enlarged homogeneous equations allow $(v,p)=(x,0)$, while $\dv v=3$. Consequently full four-component Dirichlet data for the enlargement cannot be assumed.

For local access we use the continuation in two variables of OpenAI \cite{scalar,patch}, specifically the cross, the strict Hessian criterion, the gluing lemma and the fixed-separation geometry of \cite[\S\S3.1--3.4]{patch}. We give the argument for the direct and transposed systems here. Our inner estimate is the equal-metric specialization of C\^arstea, Feizmohammadi, Krupchyk and Uhlmann \cite[Proposition 5.1]{cfku}. Their method estimates the continued kernel on annuli and recovers information from moments. The pressure block of our inverse contains a distribution on the diagonal. We keep it in the inversion identities and estimate a corrected pressure off the diagonal. A loss in the annular bound is then affordable. It yields a first-order relation between paired solutions. Transport on four complex null directions eliminates its derivative terms, leaving a value relation rigid enough to prove Theorem~\ref{th:patch}.

Sections~\ref{sec:forward}--\ref{sec:cap} prepare the physical solutions. Sections~\ref{sec:sweep}--\ref{sec:rigid} prove that an open region of agreement cannot end inside the body. The analytic details of the two product arguments are in Appendices~\ref{app:cross} and~\ref{app:estimate}. The algebra of prescribed rates and the time experiment in Sections~\ref{sec:rates}--\ref{sec:device} use only the resulting boundary theorem and the forward problem.
\section{Forward problem and boundary determination}\label{sec:forward}
\subsection{Energy spaces}
The weak form with state $(u,\beta)$ and test $(w,\tau)$ is
\begin{align}
 \mathfrak a((u,\beta),(w,\tau))
 &=\int_\Om m(2e(u):e(w)-\dv u\,\dv w)
    +\beta\dv w+\tau\dv u-(d/m)\beta\tau \notag\\
 &\qquad -w^\T((B\cdot\grad)u+Vu)\,\dd x .\label{eq:weak}
\end{align}
For a solution its value is the traction paired with the vector trace of the test. First impose zero trace and take $H^1_0(\Om)^3\times L^2(\Om)$. In the pure case use scalars modulo constants in both slots, equivalently mean-free representatives. A lift of the vector trace is compatible then exactly for zero flux.

To prove invertibility under the stated nullspace hypothesis, omit the lower terms and add a large positive vector mass. The vector block $A_+$ is coercive. Indeed the difference between the crossed derivative integral $\int m\pa_i u_j\pa_j u_i$ and $\int m(\dv u)^2$ is bounded by $C\norm{u}_2\norm{\grad u}_2$, by one integration by parts and cancellation of the second derivatives. The negative of the scalar Schur complement is
\[
 d/m+\dv A_+^{-1}\dv^* .
\]
The second summand controls the squared distance to constants by the bounded right inverse of divergence $L^2_0\to H^1_0$ on a smooth connected domain \cite[Chapter III]{galdi}. If $d\not\equiv0$, the absolute mean times $\norm{\sqrt{d/m}}_2$ is bounded by the weighted scalar norm plus a constant times this distance. This proves the shifted isomorphism. All omitted terms, including transport, are compact into the dual by the compact embedding in at least one vector slot. Fredholm theory gives bounded direct and transpose inverses in the indicated spaces. A bounded trace lift now solves the inhomogeneous trace problem. For $B=0$ and $\sym V\le0$ regularity is automatic. The strain and scalar part on the constraint is
\[
 2m|\operatorname{dev}e(u)|^2+(d/m)(1-d/3)|\beta|^2 .
\]
If it vanishes then $e(u)=0$ also where $d=0$, by the constraint. Korn's inequality with zero trace and then momentum give the conclusion.

\subsection{A normalization and a compatibility equation}
Write $g=g_m$ locally and put
\[
 v=e^\phi u,\qquad p=-e^{-\phi}\beta/2-g\cdot v,\qquad
 D_b v=\dv v+b\cdot v .
\]
For $U=(v,p)$ define
\begin{equation}\label{eq:L}
 K U=D_bv+2dp,\quad
 R U=\Delta v-2\grad p+2bp+(a\cdot\grad)v+Hv,\quad
 LU=(-R U,-2K U).
\end{equation}
Direct substitution gives $e^\phi(\dv u-d\beta/m)=K U$ and the physical momentum left side divided by $e^\phi$ equals $R U-2gK U$. In the latter calculation the terms involving $g$ outside the Hessian, scalar potential and drift correction are $-2g(\dv v+g\cdot v+p)$, which gives \eqref{eq:inv} on adding $2gK U$. These triangular transformations are isomorphisms on the energy and load spaces. The normalized form is
\begin{equation}\label{eq:normalform}
 \int_\Om\grad v:\grad w-w^\T((a\cdot\grad)v+Hv)
 -2pD_bw-2qD_bv-4dpq\,\dd x
\end{equation}
for test $(w,q)$. Its direct conormal $N=\pa_\nu v-2\nu p$ satisfies
\begin{equation}\label{eq:conormal}
 N-e^{-\phi}T\nu
 =\nu(\dv v+g\cdot v)-(\grad v)^\T\nu+g(v\cdot\nu)+(g\cdot\nu)v .
\end{equation}
Normal derivatives cancel on the right. The pure pressure mode is proportional to $(0,e^{-\phi})$, the traction ambiguity to $e^{-\phi}\nu$, and the trace functional becomes $F(e^{-\phi}v)$. The formal transpose $L^t$ replaces $(a,H)$ by $(-a,H^\T-(\dv a)I)$ and keeps $b,d$. Its conormal in Green's identity with $N$ is $\pa_\nu w-2\nu q-(a\cdot\nu)w$.

For an arbitrary pair set
\begin{equation}\label{eq:compat}
 2(1+d) S U=(\Delta+a\cdot\grad)K U-D_bR U,\qquad
 \A U=(R U,S U).
\end{equation}
The third derivatives cancel. The second derivatives of $v$ from $b\cdot\Delta v$ cancel those in $\Delta(b\cdot v)$, and
\[
 D_b((a\cdot\grad)v)=a\cdot\grad(K U-2dp)
 +(\pa_i a_j)\pa_jv_i-((a\cdot\grad)b)\cdot v .
\]
Hence $\A=\Delta I_4+\sum_i\mathcal B_i\pa_i+\mathcal D$, and likewise for the transpose construction. Homogeneous mixed distributions are smooth by interior ellipticity and have open-set unique continuation by the scalar-principal estimate in Appendix~\ref{app:cross}. For enlarged solutions the constraint error satisfies a scalar drift equation. This identity will preserve the constraint during continuation.

\subsection{Boundary layers}
For local boundary determination of the Lam\'e moduli and their derivatives by oscillatory approximation see Lin and Nakamura \cite[Theorem 1.1 and \S\S2--4]{ln}. We need the pressure profiles also at $d=0$ and the two orders of a nonsymmetric pairing.

The mixed symbol with column weights $(2,1)$ and row offsets $(0,-1)$ by blocks is
\[
 \begin{pmatrix}|\xi|^2 I&2\ii\xi\\-2\ii\xi^\T&-4d\end{pmatrix},
 \qquad \det=-4(1+d)|\xi|^6.
\]
We check the complementary boundary condition and construct the oscillatory tests together. Use inward distance $r$, inward normal $n=-\nu$, and phases $\exp(\pm\ii\varphi/h)$ with $d_{\rm tan}\varphi=ce$ under metric identification, $c>0$, $e$ a unit tangent. Suppress the sign when fixed. Write
\[
 z=r/h,\quad \xi_\pm=\pm\ii e-n,\quad Z_\pm=\pm\ii ce+n\pa_z,\quad
 D=\pa_z^2-c^2,\quad \gamma=(1+2d)^{-1}.
\]
For boundary amplitude $A$, the leading profiles of $(v,hp)$ are
\begin{equation}\label{eq:layer}
 U=e^{-cz}(I+cz\gamma\xi\xi^\T)A,\qquad
 P=-c\gamma e^{-cz}\xi^\T A .
\end{equation}
Here $U$ denotes just the vector profile. These solve $DU=2ZP$, $Z^\T U=-2dP$ because $\xi^\T\xi=0$. With physical vector amplitude $A$ the profiles of $(u,h\beta)$ are $(U,-2mP)$.

For the frozen equations with right sides $DU-2ZP=F_0$, $Z^\T U+2dP=G_0$, first solve $2(1+d)DP=DG_0-Z^\T F_0$, then solve for $U$. Polynomial multiples of $e^{-cz}$ stay in that class by inversion of $\pa_z^2-2c\pa_z$ on polynomials. Set the trace by a pure exponential. The remaining constraint error solves $D$ and decays. Adding $p_0e^{-cz}$ to $P$ and $-p_0z e^{-cz}\xi$ to $U$ changes it by $(1+2d)p_0 e^{-cz}$. This also proves uniqueness among decaying solutions since homogeneous $P$ first satisfies $DP=0$. Thus the three trace conditions complement the three decaying roots, even on a slight extension with $d>-1/2$. Smooth boundary regularity follows from the elliptic system estimates of Agmon, Douglis and Nirenberg \cite{adn} with trace offset $-2$. For a direct justification at the energy level, subtract a smooth lift and pull the form and right side back by the flows of smooth vector fields tangent to the boundary. For a null line first add a rank-one correction using smooth tests nonzero on both null vectors, moving its known value on the given solution to the right. The pulled-back form and smooth forcing depend smoothly on the flow parameters in operator and dual norms by change of variables. Differentiability of the inverse and compositions of flows therefore give all tangential derivatives in the energy space. In flattened coordinates momentum and the normal derivative of the constraint now solve for two normal derivatives of $v$ and one of $p$ by the symbol at the normal. Differentiation gives the higher orders. This reasoning applies as well to the invertible extended problems below.

For clarity, with smooth compactly supported amplitudes in a chart expand the scaled pair through $h^N$, solving the frozen equations at each order with zero higher vector traces. Taylor expansion of the smooth coefficients in $hz$ gives precisely the polynomial right sides above. Cut off at fixed inward distance. The residuals in momentum and constraint have $L^2$ norms $O(h^{N-1/2})$ and $O(h^{N+1/2})$, since the equations start at $h^{-2},h^{-1}$ and the layer gives $h^{1/2}$ in norm. In the pure case subtract a fixed unit-flux trace times the oscillatory flux, using the weighted functional if normalized. Nonstationary phase makes this correction and its fixed lift smaller than every power. The physical divergence residual now has zero integral. The form inverse, choosing representatives close to the profiles, gives an $H^1\times L^2$ error $O(h^{N-1/2})$ for either direct or transpose solutions. The profiles have norm $O(h^{-1/2})$ in this space. The error in a paired form is therefore $O(h^{N-1})$. This use of the form avoids differentiating an error on the boundary.

\subsection{Separation of the coefficient jets}\label{sec:jets}
\begin{lemma}\label{lem:boundary}
Equality of the data gives equality of $j^1m$ and of all jets of $d,b,a,H$ on $\Ga$.
\end{lemma}
\begin{proof}
We may localize after taking each limit with fixed amplitudes, since arbitrary products of test amplitudes detect the pointwise coefficient. Choose $c=1$ at the point and a second tangent unit $l\perp e$. At order $h^{-1}$ the physical form gives in the frame $(e,l,n)$ the outward matrix for the plus phase
\[
 m\begin{pmatrix}1+\gamma&0&-\ii(1-\gamma)\\
 0&1&0\\ \ii(1-\gamma)&0&1+\gamma\end{pmatrix}.
\]
Indeed integration in $z$ by the frozen equations gives the stress at zero with $U'(0)=-A+\gamma\xi\xi^\T A$ and $h\beta(0)=2m\gamma\xi^\T A$. This determines $m,d$ on the patch.

In the difference of the two forms insert a direct solution of medium 1 in the plus slot and a transpose solution of medium 2 in the minus slot. The result is zero. In the second form one may replace the direct argument by the medium 2 solution of the same trace, since the change has zero vector trace. This proves the identity without a boundary term from transport. Set $p_0=\pa_r(m_1-m_2)$ and $q_0=(B_1-B_2)\cdot\xi_+$. Use the ordered amplitudes $(A_-,A_+)=(l,l),(\xi_-,\xi_+)$. Both leading pressures and divergences vanish. Suppressing $e^{-2z}$, the strain contractions $2e_-:e_+$ equal $2,8$ respectively, from
$2A_-^\T A_++(\xi_-^\T A_+)(A_-^\T\xi_+)$.
The vector products are $1,2$. With $\int_0^\infty (1,z)e^{-2z}\,\dd z=(1/2,1/4)$ the order-zero equations are
\[
 p_0/2-q_0/2=0,\qquad 2p_0-q_0=0 .
\]
Thus $p_0=q_0=0$ and varying $e$ gives all components of $B$. Now $(n,n)$ isolates $\pa_r(d/m)$ since the scaled pressure product is $4m^2\gamma^2 e^{-2z}$. The potential first enters at order $h$. By \eqref{eq:conormal} the normalized maps agree, including their trace restrictions.

For $j\ge2$ let $D_0,C,A,J$ be the differences of inward derivatives of $d,b,a,H$ of orders $j,j-1,j-1,j-2$, respectively. Assume lower orders agree, which we have for $j=2$. Put $q_i=z^i/i!$. Up to overall sign, the coefficient of $h^{j-1}$ in the normalized form difference is
\begin{align}
0=\int_0^\infty\big[&4q_jD_0P_-P_++2q_{j-1}C\cdot(U_-P_++U_+P_-)
 +q_{j-2} U_-^\T J U_+ \notag\\
 &+q_{j-1}U_-^\T(\ii A\cdot e+(A\cdot n)\pa_z)U_+\big]\,\dd z .\label{eq:mom}
\end{align}
All lower differences vanish on the chart, so replacing a leading profile by a correction costs an extra power. We use arbitrarily large $N$ above.

Taking $l,l$ at both signs of $e$ kills $A_{\rm tan}$. Let $h_0=A\cdot n$. Pressure-free pairs now test $J-(h_0/2)I$ by $\int_0^\infty q_i e^{-2z}\,\dd z=2^{-i-1}$. The $l,l$ tests kill its tangential quadratic form. The pairs $l,\xi_+$ and $\xi_-,l$ at both signs kill the two ordered off-diagonal entries and both mixed blocks. The pair $\xi_-,\xi_+$ kills the remaining normal entry. Thus $J=(h_0/2)I$ without symmetry. Integration by parts combines the last two terms of \eqref{eq:mom} into
\[
 \tfrac{h_0}{2}\int_0^\infty q_{j-1}
 (-U_-^\T\xi_+ P_++\xi_-^\T U_+P_-)\,\dd z ,
\]
using $U_\pm'+U_\pm=-\xi_\pm P_\pm$ and $q_{j-1}(0)=0$. Now $l,n$ gives $C_{\rm tan}=0$, and $\xi_-,n$ and $n,\xi_+$ give $-2C\cdot n-h_0=0$ and $-2C\cdot n+h_0=0$. This removes $C,h_0$ and hence $J,A$. Finally $n,n$ removes $D_0$. Tangential differentiation completes the induction.
\end{proof}

\section{An exterior cap and the physical solution jets}\label{sec:cap}
\subsection{Removing the constant without changing the interior equation}
Extend the domain by a small smooth outward graph bump compactly inside $\Ga$, with connected exterior open part $E$ and enlarged domain $N$. In the nonpure case extend $d,b,a,H$ identically for both systems in $E$, using Lemma~\ref{lem:boundary} and smooth extension across a boundary chart. Keep $d>-1/2$. Requiring nonnegativity across a simple zero would obstruct this step. For bumps tending smoothly to zero the pulled-back forms converge in operator norm on $H^1_0\times L^2$ to the original ones. Indeed the diffeomorphisms tend to the identity in $C^1$ and the extensions can be kept fixed. Both enlarged operators are therefore invertible for a sufficiently small bump.

If $d\equiv0$, then $b=-\grad\phi$, so all boundary jets of $\phi$ agree. First extend $\phi,a,H$ in common with $d=0$ and $b=-\grad\phi$. In each medium the direct and transposed forms on the full space have the same null vector $k=(0,e^{-\phi})$. On the original domain a rank-one form $\ell\otimes\ell$, with $\ell(k)\ne0$, gives an isomorphism by the quotient result. The pulled-back rank-one correction preserves this property on $N$, so the original enlarged form is Fredholm of index zero with just that one null direction on each side. Now change only the normalized $d$ to $\epsilon\chi_E$ for $0\ne\chi_E\ge0$ smooth and supported compactly in $E$. Keep $b$ fixed. In the splitting off $k$ the complementary block is invertible, and the scalar Schur complement on $k$ is
\[
 -4\epsilon\int_E\chi_E e^{-2\phi}\,\dd x+O(\epsilon^2).
\]
A common sufficiently small positive $\epsilon$ thus gives actual two-sided inverses
\begin{equation}\label{eq:inverse}
 G_j=L_j^{-1}:H^{-1}(N)^3\times L^2(N)\longrightarrow H^1_0(N)^3\times L^2(N).
\end{equation}
In both regimes the operators on $N$ are local. There is no mean projection in their Green equations.

Write $G_j(y,x)$ for the distribution kernel, output first, with Lebesgue measure. Away from the diagonal it is smooth by the two enlarged equations and ellipticity of their sum. Give the first problem any four-component smooth load compactly supported in $E$. Its vector trace on the old boundary is smooth and supported inside $\Ga$, by boundary regularity at the rim. In the pure case it satisfies the weighted flux condition by restriction to $\Om$. Solve in medium 2 in $\Om$ with this trace. The direct conormals agree at the opening, after a pressure adjustment if needed. Indeed their difference on $\Ga$ annihilates the kernel of one functional in the pure case, and adding a multiple of $(0,e^{-\phi})$ cancels this entire difference.

Substitute this second interior solution for the first and keep the first exterior. The vector difference has zero trace on the old boundary and extends by zero in $H^1$. In testing \eqref{eq:normalform} the substitution changes only the conormal integral at the opening, hence changes nothing. This avoids a regularity assumption on $E$ at the rim. Uniqueness proves equality on $E\times E$ of the full kernels as distributions. The artificial scalar loads have thus been justified from the three-component data.

Let $D_0$ be the component containing $E$ of the interior in $N$ of coefficient agreement for $(d,b,a,H)$. For identical cap loads solutions agree throughout $D_0$ by continuation of their difference. Continuing in the other variable with the transpose gives kernel agreement off the diagonal in $D_0\times D_0$ since a puncture preserves connectedness. If $D_0\ne N$, choose a ball in $D_0$ touching its relative frontier at an interior point $x_*$. Such a ball is obtained by taking the distance to the complement from a point sufficiently close to an interior frontier point. Fix a source ball $E'\compact E$ away from $x_*$. Below, paired fields mean $U_j=G_j h$ with a common $h\in C_c^\infty(E')^4$.

\subsection{Which jets can be prescribed?}
\begin{lemma}\label{lem:jets}
At a point near $x_*$ the first jets of $U_1$ fill the hyperplane $K_1 U=0$. The second jets fill the space defined by
\[
 K_1 U=0,\qquad \pa_i K_1 U=0\ (1\le i\le3),\qquad R_1 U=0,\qquad S_1 U=0 .
\]
A finite family spanning each space at contact continues to span it in a smaller neighborhood, with a smooth right inverse on its range.
\end{lemma}
\begin{proof}
Represent an annihilator by a point distribution $T$ of order at most $j$, $j=1,2$. The distribution $Z$ defined by $Z(h)=T(G_1h)$ on interior tests is continuous by local elliptic estimates and \eqref{eq:inverse}. Indeed \eqref{eq:compat} expresses the enlarged forcing using at most two derivatives of the load, so all needed point evaluations are continuous in the test-function topology. Testing on $L_1$ of compactly supported pairs gives $L_1^t Z=T$. It vanishes on $E'$ and hence off the point by continuation. It is therefore a finite sum of delta derivatives.

For vector and scalar orders $l,k$ in $Z$ put $J=\max(l+2,k+1)$ with absent orders $-\infty$. If $J>j+1$, both momentum degree $J$ and constraint degree $J-1$ vanish, impossible by the invertible weighted symbol applied to the top polynomials. For $j=1$ and $J=2$, the momentum symbol requires $|\xi|^2v_0+2\ii\xi p_1(\xi)=0$. A constant vector parallel to every $\xi$ is zero, so only a scalar delta remains, giving exactly the constraint relation. Thus the first-jet rank is $15$.

For $j=2$, at $J=3$ we have $|\xi|^2v_1(\xi)+2\ii\xi p_2(\xi)=0$. The quadratic polynomial $p_2$ is divisible by $|\xi|^2$ since the latter is coprime to each coordinate. This leaves at most one top parameter. Orders $J\le2$ contribute at most three vector and four scalar parameters. The eight displayed relations are independent. At order two the scalar Laplacian occurs only in $S_1$, and $|\xi|^2A+Q_1(\xi)\xi^\T=0$ for a constant row $A$ and linear $Q_1$ forces both zero. The remaining first-order constraint is nontrivial. Finite-dimensional duality proves the claims. Ranks are constant, so invert a nonzero minor to obtain the local smooth choices.
\end{proof}

\subsection{The tensor to be continued}\label{sec:scale}
Translate and rotate so the touching ball lies below its top, and write $X=x_*+\rho x$ in that frame. Scale fields by $J_\rho=\diag(I_3,\rho)$, equations by $\rho^2J_\rho^{-1}$, and kernels by
\[
 G_{j,\rho}(x,y)=\rho J_\rho G_j(X,Y)J_\rho .
\]
This follows by the volume factor $\rho^3$. The coefficients become $d(X),\rho b(X),\rho a(X),\rho^2H(X)$. The enlarged equations have uniformly smooth bounded lower coefficients on fixed charts, including the nonvanishing $-2\grad p$. All chart coordinates for the differential equations remain Cartesian. The scaled known ball contains any fixed compact subset of the strict lower half-space for small enough $\rho$.

For sets $A,B'$ in physical balls of radii $O(\rho)$, the actual inverse satisfies
\[
 \norm{\mathbf1_A J_\rho G_j J_\rho\mathbf1_{B'}}_{2\to2}\le C\rho^2 .
\]
Indeed $H^1_0\hookrightarrow L^6$ gives a factor $\rho$ on restriction to $A$, and duality gives the factor $\rho$ for a vector load on $B'$ in $H^{-1}$. Each scalar slot has its factor from $J_\rho$. The unitary change of $L^2$ variables gives a uniformly bounded local operator for $G_{j,\rho}$ since the remaining factor is $\rho^{-2}$. On separated smaller balls, interior estimates for the enlarged system bound evaluation and its derivatives against $L^2$ sources on the other ball. By duality each resulting row is bounded there in $L^2$, and interior estimates in the second variable bound joint derivatives. This supplies the separated input used in place of the parametrix bound of \cite[p.~18]{patch}.

Suppress the scaling from now on. Set, for $x\ne y$,
\begin{equation}\label{eq:cross}
 \G(x,y)=
 \begin{cases}
 G_1(y,x)^\T & y\in D_0,\\
 G_2(y,x)^\T & x\in D_0 .
 \end{cases}
\end{equation}
On each arm it solves $L_{1,x}^t$ on the first index and $L_{2,y}$ on the second, since the coefficients coincide in the known variable. The corresponding two enlarged equations suffice for extension. Indeed the constraint applied on either index satisfies the scalar equation in \eqref{eq:compat} for that index and the other enlarged equation on the other. Their sum has open-set uniqueness. Starting with zero error on the cross preserves both mixed equations on every connected extension. We use the original Euclidean equations in this argument, undoing any conformal multipliers.

\section{Continuation at positive separation}\label{sec:sweep}
We give the construction in some detail because the two variables obey different equations and the separated region will shrink. Throughout, a product solution solves two systems on separate indices with scalar Laplace--Beltrami principal parts and smooth matrix lower terms. We use three facts from \cite[Lemma 3.1, Proposition 3.2 and Lemma 3.3, pp.~11--16]{patch}, proved in Appendix~\ref{app:cross} for convenience.

First, on bounded connected factor domains $D_i$ with observation sets $S_i$ and outputs $O_i$ compactly inside, suppose solutions satisfy
\begin{equation}\label{eq:interp}
 \norm{u}_{L^2(O_i)}\le C\norm{u}_{L^2(S_i)}^{\alpha_i}
 \norm{u}_{L^2(D_i)}^{1-\alpha_i},\qquad
 0<\alpha_i<1,\quad \alpha_1+\alpha_2>1 .
\end{equation}
A consistent $L^2$ product solution on $(D_1\times S_2)\cup(S_1\times D_2)$ extends to $O_1\times O_2$. Second, a product solution on $\{\Phi>0\}$ extends locally across a level point $\Phi=0$ with both partial gradients nonzero if, writing $a_i=\grad_i\Phi/|\grad_i\Phi|^2$ and $Q=\Hess\Phi$ in the product metric,
\begin{equation}\label{eq:criterion}
 Q[(a_1,-a_2)]+Q[(v_1,v_2)]>0
 \quad(v_i\perp a_i,\ |v_i|=|a_i|).
\end{equation}
Brackets denote evaluation twice on a vector. Third, on a compact cylinder of levels the extension proceeds downwards from an open seed containing the top and sides, upward closed at fixed base point. The test is needed only outside that seed.

\subsection{Initialization away from the diagonal}\label{sec:fixed}
\begin{lemma}\label{lem:fixed}
Given $B_0,d_0>0$, for sufficiently small fixed $\rho$ the tensor \eqref{eq:cross} extends to a neighborhood of $|x|,|y|\le B_0$, $|x-y|\ge d_0$, agreeing on the original arms there.
\end{lemma}
\begin{proof}
We adapt the construction of \cite[Proposition 3.4, pp.~16--21]{patch}. Its statement concerns connection kernels. Here the scaled bound in Section~\ref{sec:scale} supplies the needed control on separated products.

\emph{A seed of fixed opening.}
On any bounded range with positive minimum separation we first reach
\begin{equation}\label{eq:wedge}
 \min(x_3,y_3)<c_*|x-y|
\end{equation}
for a small $c_*>0$ independent of that range. For $x_0$ on the horizontal plane and scale $s>0$ take the annulus $s/2<|y-x_0|<2s$, observed on a small ball around $x_0-se_3$. Its output is an open annulus compactly inside containing radii $[4s/5,6s/5]$. A finite chain of balls gives some exponent $\alpha_2>0$ in \eqref{eq:interp}. In $x$ take a ball of radius $3\theta s$ about $x_0-\theta s e_3$ with $4\theta<1/2$. Observe the concentric ball of radius $(1-\varepsilon)\theta s$ and take output radius $(\theta+c)s$. As $\varepsilon,c\downarrow0$ its exponent approaches one. Indeed the radial weight $1/R$ gives the exponent
$(R_t^{-1}-R_o^{-1})/(R_i^{-1}-R_o^{-1})$ for inner cutoff radius $R_i$ just within the observation, target $R_t$ and fixed larger outer cutoff $R_o$ (Appendix~\ref{app:cross}). The choices are scale independent. Thus the sum exceeds one. Choose the observation balls inside their respective outputs. The observed balls lie strictly below the plane on compact positive scale ranges, hence in the known ball for small $\rho$. The two domains are separated even on closure. The cross estimate extends the tensor. For either variable fixed in a strict lower strip of known points, agreement follows by continuation in the connected output of the other variable from its observation set.

Here is the overlap detail. Inside these outputs take comparison products
\[
 B(x_0,\kappa s)\times\{(1-\zeta)s<|y-x_0|<(1+\zeta)s\}
\]
and also reverse the roles. Retain products with $\kappa',\zeta'$ in place of $\kappa,\zeta$, choosing $\zeta'=\zeta/2$, $\kappa'\ll\min(\kappa,\zeta)$. At a retained overlap both scales are comparable to the separation with ratio at most two for small constants. For like orientations lower the near-plane point by $(x_3)_++2\eta$ in the $x$ orientation, and symmetrically in the other. For opposite orientations lower both points by $\max(x_3,y_3,0)+2\eta$. Taking $\eta\ll\kappa' s_{\min}$, displacements are smaller than both comparison margins, so the paths stay in the two larger products. They end in the original lower cross with a neighborhood of agreement. Uniqueness for the sum glues on each overlap component. Points below $-\eta$ are covered directly by the cross. For the rest project the lower point onto $x_0$ and choose $s$ to be the distance of the other point to $x_0$. Taking $c_* /(1-c_*)<\kappa'$ and $\eta$ sufficiently small gives coverage of \eqref{eq:wedge}. Scale and location ranges may be enlarged with room before fixing $\rho$.

\emph{Sweeping the remaining pairs.}
As in \cite[(3.13)--(3.16)]{patch}, use $x=y+R\omega$, $|\omega|=1$, with
\[
 T=M+y_3+\epsilon_0|y'|^2,\qquad R=aT^{1+\sigma_0},\qquad
 y_3\ge-B_0-1,\quad T\le T_0,\quad M>B_0+3 .
\]
The seed \eqref{eq:wedge} is upward closed in $a$, since $y_3<(c_*-\min(\omega_3,0))R$. For each fixed $a$ test $\Phi=(|x-y|^2-R^2)/2$. Put $b_*=\grad R$. Multiply the vectors in \eqref{eq:criterion} by $R$ and combine the two real tests as a complex one with
\begin{equation}\label{eq:vectors}
 U_1=\omega+\ii v,\qquad U_2=\frac{\omega+b_*}{|\omega+b_*|^2}+\ii w,
 \quad v\perp\omega,\quad |v|=1,\quad w\perp\omega+b_*,\quad |w|=|\omega+b_*|^{-1}.
\end{equation}
Since $\omega\cdot(U_1-U_2)=b_*\cdot U_2$, the test reduces to
\begin{equation}\label{eq:sphere}
 |\pi_{\omega^\perp}(U_1-U_2)|^2-R\grad^2R(U_2,\bar U_2).
\end{equation}
Off the seed $y_3\ge c_*R$, so $|b_*|\le4/c_*$ for small $\sigma_0,\epsilon_0 T_0$. Neighborhoods of $b_*=-\omega,-2\omega$ lie in the seed. Indeed $\grad T$ is close to $e_3$ because $\epsilon_0|y'|^2\le T_0$, and
$x_3/R\le(1+\sigma_0)|\grad T|/|b_*|+\omega_3$ there, arbitrarily close from above to $0$ or $-1/2$ as the margins decrease.

Elsewhere the first square in \eqref{eq:sphere} is at least $c|b_*|^2$. Vanishing requires $\omega+b_*$ parallel to $\omega$ with length one. Near zero the real projection is $-\pi_{\omega^\perp} b_*+O(|b_*|^2)$ and $|\pi_{\omega^\perp}w|=1-\omega\cdot b_*+O(|b_*|^2)$, giving even $|b_*|^2-O(|b_*|^3)$. Use compactness on the rest. Since
$R|\grad^2 R|\le(\sigma_0+2\epsilon_0 T_0)|b_*|^2$,
choose the exclusions first, then $\sigma_0>0$ small. Choose $a_{\min},a_{\max}>0$ with
\[
 a_{\min}(M+B_0+1)^{1+\sigma_0}<d_0,\qquad
 c_*a_{\max}(M-B_0-1)^{\sigma_0}>2 .
\]
Take $T_0>2(M+B_0+1)$ so large that $c_*a_{\min}T_0^{\sigma_0}>2$, then $\epsilon_0>0$ small enough for strictness and $\epsilon_0 B_0^2\le1$. This compact cylinder has top and sides in the seed. Initialize on a slightly larger range and only then decrease $\rho$. The cylinder argument covers the target, with pairs above the top already in the seed.

Finally carry this out first on a larger target with smaller minimum separation. For fixed known $y$ in the requested range compare in $x$ on the larger ball minus a small closed ball about $y$. This connected set contains a fixed deep lower ball disjoint from all the exclusions. For fixed known $y$, and $x$ in the deep lower ball, the extension
agrees with the original $x$-arm by the lower-strip construction and
agreement on the seed. There the two original arms agree by
Section~\ref{sec:cap}. Thus the extension and $G_1(y,x)^\T$
agree on an open set of $x$ and solve the same transposed equation
throughout the punctured comparison domain. Continuation proves agreement for that $y$, and reversing the roles proves the other arm, as in \cite[p.~21]{patch}.
\end{proof}

\subsection{Shrinking the separation}\label{sec:collar}
Use the geometry of \cite[(3.3)--(3.7)]{cfku}. In the scaled chart fix the auxiliary metric $g=e^{-2\epsilon x_3}I$ for a small $\epsilon>0$. Let $\psi$ be signed $g$-distance above $x_3=-\delta_0|x'|^2$, $0<\delta_0\ll\epsilon$. Except for contact, this surface lies in the known ball for small $\rho$ on bounded charts. In a sufficiently small collar
\[
 |d\psi|_g=1,\qquad \Hess_g\psi\le-c(g-d\psi\otimes d\psi).
\]
Indeed the downward second fundamental form, in the convention $\dual{\grad_X\nu}{Y}$, acquires the positive tangential term $-\nu(\epsilon x_3)I$ inside the conformal factor, dominating $O(\delta_0)$. The signed distance uses the opposite normal. Transport surface coordinates $z'$ along the normals. Take
\[
 Y=\{|z'|\le R_0,\ |\psi|\le3t_0\},\quad t=\psi-t_0,\quad D=d_g(x,y).
\]
Fix $R_0$ small and $t_0\ll\delta_0R_0^2$ so $|t|<1/16$ and the lateral half $|z'|\ge R_0/2$ lies strictly in the known ball. Choose $\chi\in C_c^\infty(Y^\circ)$, valued in $[0,1]$, as a product. Its lateral factor changes between $0.6R_0$ and $0.8R_0$. Its height factor is one from $-t_0/20$ to $8t_0/5$ in $\psi$, zero below $-t_0/10$ and above $2t_0$. Thus changes occur in the known ball or where $t>t_0/2$. Take $2R$ within the normal radius and chart, small enough to work on a slightly larger collar.

For a large even integer $m_0$ and $0<\sigma\le1$ put
\begin{equation}\label{eq:radius}
 w=\sigma\log(1+e^{t/\sigma}),\quad r=r_\sigma=w^{m_0},\quad
 f=\log r,\quad \beta_*=\pa_t f,\quad z=r^{1/18},\quad h=r^{-2}g,\quad \ell=d_h(x,y).
\end{equation}
The radius increases strictly with $\sigma$ and tends to $r_0=t_+^{m_0}$ as $\sigma\downarrow0$. We use $\beta_*$ for the weight to distinguish it from physical pressure. Uniformly in $\sigma$,
\begin{equation}\label{eq:geometry}
 \beta_*\ge c m_0,\quad \tr_P\Hess_g f\le-c\beta_*,\quad
 |\pa^j f|\le C_j\beta_*^j,\quad \sup r^\gamma\beta_*^k=o(1)
\end{equation}
for every two-plane $P$, fixed $j\ge1,\gamma>0,k\ge0$, with $o(1)$ as $m_0\to\infty$. Indeed $\beta_*=m_0(1-e^{-w/\sigma})/w\asymp m_0/(\sigma+w)$ decreases with $t$, so the plane trace follows from that of $\psi$. For derivatives of $\log\log(1+e^v)$ use $v$ plus a smooth function of $e^v$ for $v\le1$, and the expansion of $\log(v+\log(1+e^{-v}))$ for $v\ge1$. Finally $w\le w_1<3/4$, $\beta_*\le m_0/w$. Choose $m_0$ so large that $10\sup z<R/4$ and all large-parameter requirements below hold. The smooth bounds for the enlarged systems are uniform before fixing $\rho$.

\begin{lemma}\label{lem:band}
For one sufficiently small fixed dilation, a single smooth product solution satisfying both mixed equations exists near each band
\begin{equation}\label{eq:band}
 y\in Y,\qquad \min(d_*,2r_\sigma(y)/3)\le D\le 2R,\qquad
 d_*=(t_0/2)^{m_0}/4 .
\end{equation}
It equals the first arm at centers in the known ball.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:fixed} with room for $D>d_*/2$ in the chart. Adjoin the original arm for centers in the known ball. The two agree on the intersection. We sweep $g$-spheres, reserving $h$ for the estimate. This adapts \cite[\S4.3]{patch} to the band of \cite[(3.16)]{cfku}.
On the cylinder the seed is the union of $D>d_*/2$ and the
known-center arm, restricted to the chart. For fixed $(y,\omega)$
the first condition persists as $\sigma$ increases, and the
second is independent of $\sigma$.

Multiply each enlarged equation by its own positive scalar conformal factor to realize principal metric $g$. At a fixed level take $s=r_\sigma/2$, $\Phi=(D^2-s^2)/2$, $x=\exp_y^g(s\omega)$, $b_*=\grad_g s$. In parallel frames the partial gradients are $s\omega,-s(\omega+b_*)$, both nonzero. The Hessian of $D^2/2$ on endpoint vectors is their squared difference up to $O(s^2)$ times their squared norms. In fact the Jacobi equation along the unit-time geodesic has curvature coefficient $O(s^2)$, so its endpoint interpolation differs from linear interpolation by $O(s^2)$ in $C^1$ for bounded endpoints. Using \eqref{eq:vectors} and $s\Hess_g s=s^2\Hess_g f+b_*^{\otimes2}$ gives the scaled test
\[
 |\pi_{\omega^\perp}(U_1-U_2)|^2-|b_*\cdot U_2|^2
 -s^2\Hess_g f(U_2,\bar U_2)+O(s^2).
\]
The first square is at least $|b_*|^2-C|b_*|^3$ as above. The second is at most $|b_*|^2+C|b_*|^3$ by orthogonality and equal lengths of the parts of $U_2$. Their plane trace in \eqref{eq:geometry} gives a lower bound $cs^2\beta_*-C(s^2+s^3\beta_*^3)>0$.

For each $\sigma_*>0$ use $(y,\omega,\sigma)$ as cylinder coordinates from $\sigma_*$ to $1$. The seed is upward closed. On the top $w_1>1/2$, and on sides outside the known ball $t\ge t_0/2$, hence $s>d_*/2$ there. The extension across decreasing levels therefore reaches $r_{\sigma_*}/2$ and covers \eqref{eq:band} together with the outer seed. On overlapping bands radial segments to fixed separation identify the extensions by uniqueness. Constraints persist by Section~\ref{sec:scale}. This proves the lemma without an estimate uniform down to the diagonal.
\end{proof}

In particular the union contains $y\in Y^\circ$, $\min(d_*,2r_0(y)/3)<D<2R$. On any compact set of such centers the annuli $2r_\sigma\le D\le3r_\sigma$ with $r_\sigma\ge r_c>0$ stay compactly inside this union, since every limit has $D\ge2\max(r_c,r_0(y))$. We will choose $r_c$ after fixing the dilation.

\section{From annuli to a first-order relation}\label{sec:transfer}
The following adaptation of \cite[\S\S4--6]{cfku} is the quantitative step. A fundamental solution of the four-component enlargement would give the wrong inverse. For example, the inverse of the frozen mixed principal symbol has scalar--scalar entry $-1/[4(1+d)]$ and vector--scalar column $\ii\xi/[2(1+d)|\xi|^2]$. The former represents a delta distribution. We use the full inverse in identities and correct the pressure only for estimates.

\subsection{The original kernel away from its source}
For either scaled inverse on a fixed interior chart,
\begin{equation}\label{eq:green}
 |G_j(x,y)|+D|\pa_{x,y}G_j(x,y)|\le C D^{-2},\qquad x\ne y .
\end{equation}
The constant here may depend on the dilation. In fact, for $LU=(F,h_0)$ take the divergence of the first row and insert the second. This gives
\[
 Q=2(1+d)p+h_0/2,\qquad
 \Delta Q=\dv\big(F+2bp+a\cdot\grad v+Hv-\grad(b\cdot v)\big).
\]
For an $L^2$ load, $Q$ and the field inside the divergence are bounded in $L^2$ by \eqref{eq:inverse}. The local $H^1$ estimate for the Laplacian gives an interior $H^1$ bound for $Q$, hence an $L^6$ bound for both $Q$ and $v$. Take loads in a ball about $y$ of radius $cD$ and evaluate on a disjoint such ball about $x$. There $h_0=0$, so restriction of $p$ as well as $v$ gains a factor $D$ in $L^2$. Interior evaluation for the enlarged equation costs $CD^{-3/2}$ by rescaling with all components unchanged. Duality now bounds the $L^2$ norm of a kernel row on the source ball by $CD^{-1/2}$. The transpose enlarged equation gives a second evaluation cost $CD^{-3/2}$. A derivative in either evaluation costs $D^{-1}$. This proves \eqref{eq:green} and the same bound for the transpose.

In fact on an interior cube the local distribution kernel is exactly
\begin{equation}\label{eq:delta}
 G_j(x,y)=-\frac{e_4e_4^\T}{4(1+d_j(x))}\,\delta(x-y)+G_{j,\mathrm{off}}(x,y),
\end{equation}
where the last term is the locally integrable extension from \eqref{eq:green}. To see this, the inverse corrected by adding $h_0/[4(1+d)]$ to $p$ maps $L^2$ loads boundedly into local $H^1$ by the estimate for $Q$. Restricted to the cube it is compact in $L^2$. The ordinary kernel in \eqref{eq:green} is compact too, since cutting out $D<\epsilon$ costs $O(\epsilon)$ by the two Schur integrals and leaves a Hilbert--Schmidt kernel. The difference is compact and supported on the diagonal as a distribution kernel. It sends inputs supported in a subcube into the same closed subcube by testing off it and using density. Partition into subcubes of mesh tending to zero. Orthogonality bounds its norm by the largest norm on a single subcube. Those norms tend to zero by compactness, since unit inputs on shrinking cubes converge weakly to zero. This proves \eqref{eq:delta}.

\subsection{Two exact identities}
Choose $\theta=\theta_0(D/r(y))$ with $\theta_0=0$ through $2$ and $\theta_0=1$ from $3$ onwards. On the full tube $D<R,\ y\in Y^\circ$, put
\[
 K_0=\theta\G,\qquad F_0=L_{1,x}^t K_0,\qquad C_0=L_{2,y}K_0 ,
\]
using zero for $K_0$ in the inner hole. Extend only $F_0,C_0$ by zero in $x$ through their common zero collar at $D=R$. They are supported on $2r\le D\le3r$. Commutation on tensor indices gives $L_{2,y}F_0=L_{1,x}^t C_0$ globally in $x$. For paired cap fields the identities are
\begin{equation}\label{eq:repro}
 K_0=(L_1^t)^{-1}F_0\quad\text{on the tube},\qquad
 \int F_0(w,y)^\T U_1(w)\,\dd w=U_2(y) .
\end{equation}
For the first, the difference is homogeneous in both variables, since $(L_1^t)^{-1}L_1^t C_0=C_0$. At known lower centers let $P_y(x)=G_1(y,x)^\T$ distributionally and $T_y=(\theta-1)P_y$, with $\theta-1$ extended by zero outside the tube. There $F_0=\delta_y I+L_1^t T_y$. For a compactly supported smooth load $h$ on the dilated domain and $c\in\R^4$,
\[
 \dual{(L_1^t)^{-1}(F_0c)}{h}
 =\dual{F_0c}{G_1h}
 =c^\T(G_1h)(y)+\dual{T_yc}{h}
 =\dual{\theta P_yc}{h}.
\]
Here $\theta$ is extended by one outside the tube for this
calculation only. The delta in $P_y$ cancels that in $T_y$.
The term $\delta_y I$ in $F_0=\delta_y I+L_1^tT_y$ comes from
the full inverse identity. Uniqueness for the enlarged sum on the connected full tube proves the first equality. For the second, applying $L_{2,y}$ under the integral gives zero by moving $L_{1,x}^t$ off $C_0$ onto $U_1$, homogeneous throughout the chart. The same compact correction returns $U_1(y)=U_2(y)$ on the lower open set. Continuation proves the second equality throughout. All operations use fixed $\sigma>0$. In particular a zero extension of $K_0$ across the outer tube, which could add an unwanted surface source, has not been used.

Define the inner annular size
\[
 M(y)^2=r^{-2}\int_{2r<D<3r}|\G(x,y)|^2\,\dd x .
\]
Integration by parts in $F_0=[L_{1,x}^t,\theta]\G$ gives, for a column $(w,q)$ of $\G$ tested against $U=(v,p)$, the integral of
\[
 w\cdot\big(2\grad\theta\cdot\grad v+(\Delta\theta+a_1\cdot\grad\theta)v
 -2p\grad\theta\big)+2q\,v\cdot\grad\theta .
\]
The $L^1$ cost of $\G$ on the annulus is at most $Cr^{5/2}M$. Consequently
\begin{equation}\label{eq:cost}
 \left|\int F_0^\T U\right|\le Cr^{5/2}M
 \big(r^{-2}\sup |v|+r^{-1}\sup(|\grad v|+|U|)\big)
\end{equation}
with suprema on $D\le3r$. If $v,p,\grad v$ vanish at the center this costs $O(r^{5/2}M)$ for bounded second jets.

Take four paired columns $E_j$ with identity values at contact before dilation. After dilation divide the fourth column by $\rho$. On bounded charts both matrices converge smoothly to a triangular matrix with identity diagonal and upper right column $\grad v^{(4)}(x_*)x$, by Taylor expansion from the common side. Thus both frames are invertible on $Y$ for sufficiently small $\rho$, a requirement included in the preceding choice. For $z/2<D(x,y)<3z$ use the first identity in \eqref{eq:repro} to test against $U(w)=G_1(w,x)$, column by column. Since $\theta=1$ there, the kernel formula for the transposed
inverse gives
\[
 \G(x,y)^\T=\int F_0(w,y)^\T G_1(w,x)\,\dd w .
\]
The integrand only uses the smooth part away from $w=x$. Subtract $E_1(w)E_1(y)^{-1}U(y)$, whose output is known from the second identity. The residual vanishes at $y$ and its $C^1$ norm on the small ball is at most $Cz^{-3}$ by \eqref{eq:green}. Hence
\begin{equation}\label{eq:outer}
 |\G(x,y)|\le C z^{-3}(1+r^{3/2}M(y))\qquad (z/2<D<3z).
\end{equation}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\fill[sea!9] (0,0) rectangle (6.4,3.45);
\fill[white] (0,0.95) .. controls (2,2.65) and (4.4,2.65) .. (6.4,.95) -- (6.4,3.45) -- (0,3.45) -- cycle;
\draw[sea,thick] (0,.95) .. controls (2,2.65) and (4.4,2.65) .. (6.4,.95);
\draw[ink,dashed] (0,.35) parabola bend (3.2,2.225) (6.4,.35);
\draw[ink,thin] (0,2.225)--(6.4,2.225);
\fill[ink] (3.2,2.225) circle (1.7pt);
\node[above] at (3.2,2.29) {contact $x_*$};
\node[sea] at (3.2,1.05) {known ball};
\node[ink] at (3.2,.48) {supporting surface $\psi=0$};
\draw[ink,->] (1.13,.52)--(.55,.95);
\node[anchor=west,font=\small\bfseries] at (0,3.65) {(a) Center chart};
\begin{scope}[xshift=7.1cm]
\node[anchor=west,font=\small\bfseries] at (0,3.65) {(b) Distance from the center $y$};
\fill[sea!20] (1.38,.86) rectangle (2.42,1.76);
\fill[rust!17] (4.43,.86) rectangle (5.55,1.76);
\draw[->,ink] (0,.86)--(7,.86) node[right] {$D$};
\foreach \x/\lab in {0/0,.65/{r/2},1.38/{2r},2.42/{3r},4.43/{z},5.55/{2z},6.58/{R}}{
\draw[ink] (\x,.92)--(\x,.8) node[below] {$\lab$};}
\draw[sea,thick] (.65,1.76)--(1.38,1.76)--(1.38,1.87)--(2.42,1.87)--(2.42,1.76)--(4.43,1.76);
\draw[rust,thick] (4.43,1.76)--(4.43,1.87)--(5.55,1.87)--(5.55,1.76)--(6.58,1.76);
\node[sea] at (1.9,2.24) {evaluation};
\node[rust] at (5,2.24) {outer cutoff};
\node at (1.9,1.3) {$F_0$};
\node at (5,1.3) {$\xi'$};
\draw[ink,->] (4.38,2.65) to[bend right=10] node[above] {$\eqref{eq:outer}$} (2.52,2.63);
\end{scope}
\end{tikzpicture}
\caption{The known ball supplies the lower centers. In the radial diagram (distances schematic) the continued tensor reaches $r/2$. The commutator at $2r$ to $3r$ represents evaluation. Subtracting four solutions there bounds the outer cutoff error at $z=r^{1/18}$ in terms of the inner norm.}\label{fig:annuli}
\end{figure}

\subsection{The estimate with a loss}
Write $k_*=5/2$, $W=\ell^{k_*}$ and
$\mathcal O_\sigma=\{y\in Y^\circ,\ \ell>1,\ D<4z\}$.
The specialization of \cite[Proposition 5.1, (5.1), p.~21]{cfku} that we need is
\begin{equation}\label{eq:product}
 \int_{\mathcal O_\sigma}W\beta_*(|\pa V|^2+D^{-2}|V|^2)
 \le C\int_{\mathcal O_\sigma}W(|\Delta_x V|^2+|\Delta_y V|^2).
\end{equation}
Here $\pa$ includes both variables, with coordinate measure throughout. The test vanishes near the outer and lateral faces and is free at $\ell=1$. Both principal metrics are Euclidean. Thus the discrepancy in \mbox{\cite[(3.8)]{cfku}} is zero. Appendix~\ref{app:estimate} gives the proof, including $\ell=(1+o(1))D/r$ on this tube. Sum \eqref{eq:product} over entries and absorb the squared smooth lower terms by $\inf\beta_*$ large. This permits the two enlarged systems on the right.

Apply it to $V=\chi(y)\xi(D/z)\G$, with $\xi$ one through $1$ and zero from $2$. This is smooth up to the inner face since there $D>2r/3$. On $2r<D<3r$ the left controls $\norm{\chi M}_2^2$. Only cutoff errors remain, as indicated in Figure~\ref{fig:annuli}. On the upper transition of $\chi$ separation is bounded below independently of $\sigma$, and on the other transitions \eqref{eq:green} applies to the known arm. Squared terms from these derivatives cost per lower center at most
\begin{equation}\label{eq:strip}
 C r^{-k_*}\int_{2r/3}^{4z}u^{k_*-4}\,\dd u\le C r^{-3}.
\end{equation}
This uses $|\pa\G|\le CD^{-3}$ there and the volume factor $u^2$. Derivatives of the outer cutoff of orders one and two cost $C/z,C/z^2$ by \eqref{eq:geometry}, since $z\beta_*=o(1)$.

For the remaining gradient error take a smooth $\xi_1$ supported in $(1/2,3)$ and one on $[1,2]$. Multiply the sum equation for $\G$ by $\chi^2(z/r)^{k_*}z^{-2}\xi_1(D/z)^2\bar\G$ and integrate by parts. The logarithmic derivative of $(z/r)^{k_*}z^{-2}$ is $O(1/z)$. Cauchy's inequality absorbs half the weighted gradient. The remaining gradient cost on $z<D<2z$ is bounded by
\[
 C\int_{z/2<D<3z}(z/r)^{k_*}
 \big(\chi^2 z^{-4}+|\pa\chi|^2 z^{-2}\big)|\G|^2\,\dd x\,\dd y .
\]
The second term satisfies the same strip bound. Using \eqref{eq:outer} for the first and $r_-=r_\sigma(-1.1t_0)$, the smallest radius needed on the cutoff support, yields
\begin{equation}\label{eq:loss}
 \norm{\chi M}_2^2\le C(1+r_-^{-3})
 + C\int_Y\chi^2 r^{-k_*}z^{k_*-7}(1+r^3 M^2)\,\dd y .
\end{equation}
As $k_*+(7-k_*)/18=11/4$, the coefficient of $M^2$ carries $r^{1/4}$. Take $r_c>0$ small after dilation to absorb on $r<r_c$. For $r\ge r_c$ compactness after Lemma~\ref{lem:band} bounds the annuli uniformly. We conclude
\begin{equation}\label{eq:M}
 \norm{\chi M}_2^2\le C(1+r_-^{-3}).
\end{equation}

\begin{prop}\label{prop:relation}
On a fixed neighborhood of contact there are smooth matrices $A,P_i$ such that for every paired field
\begin{equation}\label{eq:relation}
 U_2=A U_1+\sum_{i=1}^3 P_i\pa_i U_1 .
\end{equation}
\end{prop}
\begin{proof}
Restrict to a small neighborhood where $\chi=1$, $t<-0.9t_0$. At each $y$ subtract a linear combination from the spanning list of Lemma~\ref{lem:jets} matching the first jet of $U_1$. The coefficients depend smoothly and linearly on that jet and are held fixed in the integration variable. The output residual is independent of $\sigma$ by \eqref{eq:repro}. By \eqref{eq:cost} and \eqref{eq:M} its squared $L^2$ norm on a smaller neighborhood is bounded by
\[
 C_U r_\sigma(-0.9t_0)^5\big(1+r_\sigma(-1.1t_0)^{-3}\big)\longrightarrow0 .
\]
Indeed $r_\sigma(-a)\sim\sigma^{m_0}e^{-m_0 a/\sigma}$ for $a>0$ and $5(0.9)>3(1.1)$. The residual vanishes pointwise by smoothness. Writing the resulting evaluation on jets using the fixed right inverse gives \eqref{eq:relation}.
\end{proof}

\section{Eliminating derivatives and recovering the material}\label{sec:rigid}
\subsection{Four null directions}
We show that \eqref{eq:relation} reduces to a relation on values. Compare the constrained transport frames in \cite[Lemma 4.1 and Proposition 5.3]{elastic}. Here the transport is for a first-order symbol on a known Euclidean chart.

Write $P(\zeta)=\sum P_i\zeta_i$ and let $\mathcal B_j(\zeta)$ denote the first-order symbol of $\A_j$ with $\pa_i$ replaced by $\zeta_i$. For a nonzero complex null vector $\zeta\cdot\zeta=0$ set
\[
 E_\zeta=\{(v,p)\in\C^4:\zeta\cdot v=0\}.
\]
This space is invariant under $\mathcal B_1(\zeta)$ because the vector row is $(a_1\cdot\zeta)v-2\zeta p$. For any $Z\in E_\zeta$ prescribe vanishing values and first derivatives with $\pa_i\pa_j U_1=\zeta_i\zeta_j Z$ at a point. These jets satisfy all eight relations of Lemma~\ref{lem:jets}. Apply $\A_2$ to \eqref{eq:relation} and subtract $(A+\sum P_i\pa_i)\A_1U_1$. The third derivatives and the value coefficient times the Laplacian cancel. Using the chosen jets after differentiating the identity gives, for $P_\zeta=P(\zeta)|_{E_\zeta}$,
\begin{equation}\label{eq:transport}
 2(\zeta\cdot\grad)P_\zeta+\mathcal B_2(\zeta)P_\zeta
 -P_\zeta\mathcal B_1(\zeta)|_{E_\zeta}=0 .
\end{equation}
On the known ball $P_\zeta=0$ because $U_2=U_1$ there and first jets with value zero and derivatives $\zeta_i Z$ are admissible.

Use $\zeta=e_3\pm\ii e_1,e_3\pm\ii e_2$, with $e_3$ normal to contact. In each parallel real plane of a given direction the principal derivative in \eqref{eq:transport} is a Cauchy--Riemann operator up to a constant. Applying its conjugate yields a planar Laplacian system with smooth first and zero order terms. Every such plane through a sufficiently small neighborhood of contact meets the known ball within the larger chart, as is seen by moving a short fixed distance downwards. Take the larger chart to be a ball. Planar open-set uniqueness gives $P_\zeta=0$ for all four choices near contact.

In each row the pressure column of $P(\zeta)$ is a linear form vanishing on a spanning set. The velocity row, transposed, is a linear map taking each of the four vectors into its own line. It preserves both coordinate planes and hence their intersection $\C e_3$. Adding the two eigenvector equations for each conjugate pair shows that the eigenvalues coincide with the one on $e_3$. Subtracting gives the same eigenvalue on $e_1,e_2$. Therefore the only derivative left is a multiple of $\dv v_1$, which is a value expression by $K_1 U_1=0$.

\subsection{Rigidity of the value relation}
Undo the fixed dilation. Write
\[
 v_2=A_*v_1+c p_1,\qquad p_2=h^\T v_1+\alpha_*p_1 .
\]
This smooth matrix equals the identity on the known ball by free values and is invertible near contact. Insert the identity in the equations before taking numerical linear combinations of jets. In the second constraint, arbitrary $\grad p_1$ gives $c=0$ and arbitrary trace-free vector derivatives give $A_*=\alpha I$. Eliminate $\Delta v_1$ in the second momentum by the first. The pressure gradient has coefficient $2(\alpha-\alpha_*)$, so $\alpha_*=\alpha$. The trace-free part $M$ of $\grad v_1$ gives
\[
 M(2\grad\alpha+\alpha(a_2-a_1))-2M^\T h=0 .
\]
The tests $M=e_i e_j^\T$, $i\ne j$, force $h=0$ and the parenthesis to vanish. Now the constraint gives $d_2=d_1$ and $\grad\alpha+\alpha(b_2-b_1)=0$. The pressure coefficient in momentum gives $-\grad\alpha+\alpha(b_2-b_1)=0$. Thus $\alpha$ is constant and equals one. We obtain $a_2=a_1$, $b_2=b_1$, and by free vector values $H_2=H_1$. This contradicts the relative frontier. The normalized coefficients agree throughout $N$.

\begin{proof}[Completion of Theorem~\ref{th:patch}]
Necessity of the invariants follows from the preceding argument and Lemma~\ref{lem:boundary}. Conversely they give the identical normalized equations, trace conversion, and conormal correction \eqref{eq:conormal}, including the pure quotient. For the physical description put $f=e^{\phi_2-\phi_1}$, $k=\grad\log f$. Equality of $b$ gives $(2d-1)k=0$. In the difference of $H$ the factor $4d-4$ on $g_{m_1}k^\T+kg_{m_1}^\T+kk^\T$ can thus be replaced by $-2$. Combining $\grad^2\log f+kk^\T=f^{-1}\grad^2 f$ and its trace with $\grad m_1=2m_1g_{m_1}$ gives precisely \eqref{eq:gauge}, including the positive drift term. The algebra is reversible.
\end{proof}

\subsection{Static elasticity, inertia and flow}
\begin{cor}\label{cor:static}
If $V=0$ in both systems, the patch determines $m,d,B$. In particular the static map determines both smooth isotropic Lam\'e moduli under $\mu>0$, $3\lambda+2\mu>0$ on the closure. If $V=qR$ with $m,d,B,R$ independent of $q$, two distinct regular real values of $q$ determine all four fields. For $d\equiv0$ a single regular map determines $m,B,V$.
\end{cor}
\begin{proof}
In the first case the trace of \eqref{eq:gauge} gives
$5\dv(m_1\grad f)+3B_1\cdot\grad f=0$. Extend $f-1$ by zero through a smaller patch, extending coefficients smoothly. The zero Cauchy data introduce no distributional source. Scalar continuation gives $f=1$. The static case has $B=0$, $m=\mu$, $d=\mu/(\lambda+\mu)$ and is regular by energy. In the two-parameter comparison the same $f$ applies at both values. Subtraction gives $R_2=f^2R_1$ and the constant equation just used. In the pure case $(2d-1)\grad f=0$ already suffices.
\end{proof}

If both $V_j$ are scalar matrices, the trace-free part of
\eqref{eq:gauge} gives $\operatorname{dev}e(m_1\grad f)=0$.
The argument in Section~\ref{sec:rates} for two scalar matrices
then gives $f=1$. In particular, one nonzero regular $q$ suffices
for scalar density.

With unrestricted positive symmetric matrix density, one nonzero regular $q$ need not suffice even for $B=0$. Start at constant $d=1/2$, constant shear and positive scalar density, choosing $q$ below the first positive eigenvalue. Take a small nonconstant positive perturbation $f$ of one supported in the sense $f-1\in C_c^\infty(\Om)$. Set $R_2=f^2 R_1+(f/q)\LL_{m_1}f$. Positivity persists and \eqref{eq:gauge} gives identical maps. The changing shear is important here. Barcel\'o et al.\ \cite{barcelo} treat symmetric matrix density in a homogeneous isotropic elastic background. Diao et al.\ \cite[Theorem 1.1]{dddz} treat simultaneous recovery with scalar density at one regular frequency from full data. Beretta et al.\ \cite[Theorem 2.3]{beretta} use local data at a low frequency with piecewise constant coefficients on a known partition.

For an incompressible steady flow $U$ with unit density and linear drag $-D U$, take the first variation of stress traction at a regular steady branch with fixed forcing. The incremental system has $B=-U$, $V=-\grad U-D$. Thus the ordered derivative on $\Ga$ determines viscosity, $U$ and $D$. Indeed the convection remainder satisfies
\[
 \left|\int w^\T(u\cdot\grad)v\right|
 \le \norm{w}_3\norm{u}_6\norm{\grad v}_2
 \le C\norm{w}_{H^1}\norm{u}_{H^1}\norm{v}_{H^1}.
\]
After lifting a flux-free trace increment, the implicit function theorem on the pressure quotient applies by the forward isomorphism. Differentiating the weak traction against a lift gives \eqref{eq:obs}. The result is local to the chosen branch and needs no absolute steady traction.

\section{Sharp numbers of prescribed Laplace rates}\label{sec:rates}
Let the smooth real coefficients satisfy, on the closure,
\begin{equation}\label{eq:admissible}
 \mu\ge0,\qquad \eta>0,\qquad \delta,k\ge0,\qquad l>0,\qquad
 3k\ge\delta\mu,\qquad 3l>\delta\eta,\qquad R=R^\T>0 .
\end{equation}
Let $C\in C^\infty(\bar\Om;\R^{3\times3})$ and
$P\in C^\infty(\bar\Om;\R^3)$. In the scalar-matrix cases below,
the scalar factor may also vary with position. Assume regularity for all $s>0$ in the following law,
\begin{equation}\label{eq:law}
 m_s=\mu+s\eta,\qquad d_s=\delta\frac{\mu+s\eta}{k+sl},\qquad
 B_s=sP,\qquad V_s=-s C-s^2 R .
\end{equation}
For instance this holds if $P=0$ and $\sym C\ge0$, or under the damping hypothesis of Section~\ref{sec:device}. The inequalities imply $0\le d_s<3$. Where $\delta>0$ the elastic and viscous first Lam\'e coefficients are $k/\delta-\mu$ and $l/\delta-\eta$. The compressibility data are $\{\delta=0\}$ and the functions
$k/\delta,l/\delta$ on $\{\delta>0\}$. Separate identification of the three factors $\delta,k,l$ would be impossible. For a scalar Kelvin--Voigt inverse problem with time-dependent viscosity and a simplicity hypothesis see \cite{qiu}.

\begin{theorem}[Prescribed rates]\label{th:rates}
On any common open patch, equality of the complete data at any prescribed distinct positive real rates of the number in the third column implies equality for all positive rates. Each count is sharp in the worst case over bodies and patches.
\begin{center}
\begin{tabular}{llcc}
\toprule
Inertia $R$ & Damping matrix $C$ & Sufficient & Can fail at\\
\midrule
Matrix & Matrix & 5 & 4\\
Scalar matrix & Matrix & 4 & 3\\
Scalar matrix & Scalar matrix & 2 & 1\\
\bottomrule
\end{tabular}
\end{center}
For the full class, equality at all rates is equivalent to a common $d_s$ for every $s>0$ and a smooth positive $f$ such that
\begin{equation}\label{eq:allgauge}
\begin{gathered}
 f=1,\quad\grad f=0\quad\text{on }\Ga,\qquad
 (2d_s-1)\grad f=0\quad(s>0),\qquad \mu_1\grad f=0,\\
 (\mu_2,\eta_2,R_2,P_2)=f^2(\mu_1,\eta_1,R_1,P_1),\\
 C_2=f^2 C_1-f\LL_{\eta_1}f-f(P_1\cdot\grad f)I .
\end{gathered}
\end{equation}
Only admissible transformations are retained. In particular the sets $\{\mu=0\}$ and $\{\delta=0\}$, the ratio $\mu/\eta$, and $R/\eta$ are determined. All physical coefficients are unique if the set $\{\mu=0,\ d_s=1/2\text{ for all }s>0\}$ has empty interior.
\end{theorem}

\subsection{Five and four rates}
Write $r_j=\mu_j/\eta_j$. Equality of $d_s$ at three rates makes the two fractions identical by clearing denominators. At a point where $r_1\ne r_2$, a common nonconstant fraction is impossible since its numerator root would be both $-r_1$ and $-r_2$. Further, $a_s=(P/\eta)s/(s+r)$ at two rates forces both $P$'s to vanish at that point. If the constant fraction differs from $1/2$, equality of $b_s$ gives equality of
\[
 \grad\log m_{j,s}=\grad\log\eta_j+\frac{\grad r_j}{s+r_j}
\]
at three or more rates. Clearing denominators again gives a polynomial of degree at most two. Equality of the rational functions at distinct poles forces $\grad r_1=\grad r_2=0$.

At the exceptional fraction $d_s=1/2$ define $\mathcal E(N)=2N+\tr(N)I$. At the point in question
\[
 H_j(s)=-\mathcal E\left(\frac{\grad^2\sqrt{m_{j,s}}}{\sqrt{m_{j,s}}}\right)
 -\frac{s C_j+s^2 R_j}{\eta_j(s+r_j)} .
\]
No derivative of $P$ or of $d_s$ occurs. The matrix polynomial
$\mathcal P=(s+r_1)^2(s+r_2)^2(H_1-H_2)$ has degree at most five. Indeed the Hessian quotient equals
$\grad^2m/(2m)-\grad m\grad m^\T/(4m^2)$. Hence
\begin{equation}\label{eq:poles}
 \mathcal P(-r_j)=(-1)^{j+1}\frac{(r_1-r_2)^2}{4}
 \mathcal E(\grad r_j\grad r_j^\T).
\end{equation}
Let $n=5$ in the general case and $n=4$ for scalar inertia.
Put $\Pi(s)=\prod_{i=1}^n(s-s_i)$ and $Q=\mathcal P/\Pi$.
This is a polynomial, constant for $n=5$ and at most affine
with scalar slope $R_2/\eta_2-R_1/\eta_1$ for $n=4$.
Thus $(-1)^n(Q(-r_1)-Q(-r_2))$ is a scalar matrix.
By \eqref{eq:poles} it equals
\[
 \frac{(r_1-r_2)^2}{4}\,
 \mathcal E\left(\sum_{j=1}^2
 \frac{\grad r_j\grad r_j^\T}{|\Pi(-r_j)|}\right).
\]
Since $\mathcal E$ acts by twice the identity on trace-free
matrices, the positive semidefinite sum is scalar. Its rank
is at most two in dimension three, so it vanishes. Both
gradients are zero. Only polynomials were evaluated at
nonpositive arguments.

The difference $r_1-r_2$ is constant on each component of its open nonzero set. Such a component would also be relatively closed by continuity and local connectedness. It cannot fill $\Om$ since two measured shear values give equality of $\mu,\eta$ on the patch. Thus $r_1=r_2$. Set $f=\sqrt{\eta_2/\eta_1}$, common to all rates. Theorem~\ref{th:patch} gives the boundary conditions and the gradient restriction in \eqref{eq:allgauge}, the latter at all rates since $d_s$ is linear fractional. It gives $P_2=f^2P_1$, and comparison of the quadratic polynomials for $V_s$ gives the formulas for $R,C$ and $\LL_{\mu_1}f=0$.

For $Y=\mu_1\grad f$ the last equation gives $\dv Y=0$ by tracing and then $e(Y)=0$. Permuting differentiated skew identities gives $\grad^2Y=0$. An affine infinitesimal rigid motion zero on a patch is zero, since a nonzero skew matrix in three dimensions has a one-dimensional kernel. This proves $\mu_1\grad f=0$ without division at its zeros. Substitution in Theorem~\ref{th:patch} proves sufficiency. When $f=1$ the common $d_s$ and $m_s$ give both ratios on $\{\delta>0\}$. If the exceptional set has interior the obstruction can be genuine. For instance take $P=0$ and strictly positive symmetric $C$ there, nonnegative elsewhere. Vary $f$ by a small smooth bump about one compactly inside this region and scale $k,l$ by $f^2$ with $\delta$ unchanged. Equation \eqref{eq:allgauge} preserves positive drag there for sufficiently small perturbations.

\subsection{Two scalar matrices}
At each measured rate separately let $f=\sqrt{m_{2,s}/m_{1,s}}$. The scalar potential and scalar transport correction in \eqref{eq:gauge} imply the conformal Killing equation $e(Y)=hI$ for $Y=m_{1,s}\grad f$, $h=\dv Y/3$. The partial-boundary rigidity used here is also a consequence of the trace-free Korn inequality \cite[Lemma 4.2]{korn}. Directly,
\[
 \pa_i\pa_jY_k=\delta_{ik}\pa_j h+\delta_{jk}\pa_i h-\delta_{ij}\pa_k h .
\]
Taking divergence in $k$ and tracing gives $\Delta h=0$, hence $\grad^2 h=0$. Tangential derivatives of the zero boundary value of $Y$ vanish on $\Ga$. The equation gives $h=0$ and $\grad Y=0$ there. Differentiating along a boundary curve twice now gives $\grad^2 Y(\tau,\tau)=0$ for unit tangents $\tau$, which by the displayed formula forces the normal derivative of $h$ to vanish. Consequently $h=0$, $Y=0$ and $f=1$ everywhere. Two rates determine $\mu,\eta$, the two ratios from $m_s/d_s$ where positive, $P$, and $C,R$ from $-V_s/s$. One prescribed rate $s_0$ cannot distinguish small constant scalar changes $\Delta C=-s_0\Delta R$ about strictly positive constants.

\subsection{Positive materials that agree at the prescribed nodes}\label{sec:counter}
We construct failure for every list of $n=3$ or $4$ distinct positive nodes $s_i$. Use the unit ball and an open patch in $x=x_1<-1/2$ on its boundary. Use coefficients depending only on $x$, with $\delta=1$, $k=2\mu$, $l=2\eta$, $P=0$. Thus $d_s=1/2$ everywhere. Fix $c>0$, $0\ne\psi\in C_c^\infty(0,1/2)$ and let
\[
 t=\varepsilon\psi^2,\quad r=c+t,\quad E=I+2e_1e_1^\T,\qquad
 (\eta_1,\mu_1)=(1,c),\qquad(\eta_2,\mu_2)=(u^2,ru^2).
\]
The positive function $u$ will be chosen below. With spatial primes the geometric term in $H_2$ is $-E\lambda(s)$, where
\[
 \lambda(s)=\frac{(u\sqrt{s+r})''}{u\sqrt{s+r}}
 =a+\frac b{s+r}-\frac e{(s+r)^2},\qquad
 a=u''/u,\quad b=t'u'/u+t''/2,\quad e=(t')^2/4 .
\]
Let $\Pi_n(s)=\prod_i(s-s_i)$ and $I_t(s)=(1-\Pi_n(s)/\Pi_n(-r))/(s+r)$, the polynomial interpolating $1/(s+r)$ at the nodes. Set
\[
 N(s)=a(s+c)(s+r)+b(s+c)-e+et I_t(s).
\]
At the nodes this equals $(s+c)(s+r)\lambda(s)$. Enforce $N(0)=0$ by solving
\[
 cr u''+ct'u'+(ct''/2-e+et I_t(0))u=0,\qquad u(-1)=1,\quad u'(-1)=0 .
\]
The coefficients are smooth in $\varepsilon$ with $cr\ge c^2$. Thus $u\to1$ smoothly on the closed interval, remains positive for small $\varepsilon>0$, and equals one to the left of the bump.

Set $R_1=I$ and define
\begin{equation}\label{eq:construct}
 C_1=cI+E\,\frac{N(-c)}{-ct},\qquad
 \frac{C_2+sR_2}{u^2}
 =\frac{(s+r)(C_1+sI)-E N(s)/s}{s+c}.
\end{equation}
The first quotient extends smoothly since $N(-c)=e[-1+tI_t(-c)]$ and $e/t$ extends as $\varepsilon(\psi')^2$. In the second, $N(s)/s$ is polynomial and the numerator vanishes at $-c$, also where $t=0$. Since $\deg N\le3$, division gives an affine polynomial with smooth symmetric coefficients. As $\varepsilon\downarrow0$ the two $C_j$ tend uniformly to $cI$ and $R_2$ to $I$. The shear and bulk moduli, viscosity, drag and inertia are strictly positive for sufficiently small $\varepsilon$. For $n=3$, $\deg N\le2$, so $R_2=u^2I$ exactly.

At the nodes the normalized matrices coincide by \eqref{eq:construct}. More precisely,
\begin{equation}\label{eq:gap}
 H_1-H_2=E\left(\lambda(s)-\frac{N(s)}{(s+c)(s+r)}\right)
 =\frac{Eet\,\Pi_n(s)}{\Pi_n(-r)(s+c)(s+r)^2}.
\end{equation}
Both $b_s$ vanish and the shear jets coincide near the patch. This proves equality of the sampled maps. For each other positive $s$ the gap has fixed sign and is definite on an open slab with $et>0$.

One can see separation directly. Eliminating $p$ gives $\Delta v+2\grad\dv v+H_jv=0$. For any fixed nonzero supported trace the normalized quadratic form on solutions is the minimum of
\[
 \int_\Om |\grad v|^2+2|\dv v|^2-v^\T H_jv\,\dd x .
\]
Indeed, on zero trace the operator $-\Delta v-2\grad\dv v-H_jv$ is the negative of the physical momentum divided by $\sqrt{m_{j,s}}$, with physical field $v/\sqrt{m_{j,s}}$. Pairing with $v$ identifies the integral with the coercive physical energy. On a fixed nonzero trace the Euler equation and strict convexity then give the asserted minimum by \eqref{eq:normalform}. The boundary conversion is common. Equality of minima would force the minimizer of the larger form to vanish on the slab by \eqref{eq:gap}. Its associated pressure vanishes there too, so continuation would contradict the trace. This completes the proof of Theorem~\ref{th:rates}. The lower bounds concern prescribed rates, with no assertion about adaptive choices or a requirement of full-boundary access.

\section{An ordered boundary map from one scalar record}\label{sec:device}
We now prescribe one experiment. Choose a closed coordinate disk inside the available patch with a nonempty open clamped complement. Throughout this section $\Ga$ means the \emph{interior of this disk}. Let $x=(x_1,x_2)$ be its bounded coordinates and use surface measure $\dd S$. The apparatus and its memory are spatially distributed. Only the drive and the recorded time series are scalar.

\subsection{The body on its actual trace space}
Let $X$ be the vector $H^{1/2}(\pa\Om)$ traces supported on the closed disk, with the full zero-extension norm, and $Z=L^2(\Ga,\dd S)^3$. Smooth traces compactly supported in $\Ga$ are dense in $X$ by shrinking slightly in the coordinate chart and mollifying. These operations converge in the full $H^{1/2}$ norm by smooth approximation and uniform bounds for dilations near the identity. For a flux restriction correct the approximants by a fixed smooth unit-flux trace.
Define $Y$ to consist of $H^1$ vector fields with trace in $X$, divergence zero almost everywhere on $\{\delta=0\}$, and
\[
 \norm{u}_Y^2=\norm{u}_{H^1}^2+\int_{\delta>0}|\dv u|^2/\delta\,\dd x<\infty.
\]
It is complete by closedness of multiplication by $\delta^{-1/2}$ on the positive set. The trace $J_0:Y\to Z$ has range $X_0=X$ if $\delta\not\equiv0$ and $X_0=\ker F$ in $X$ otherwise. Indeed start with a bounded ordinary lift and correct its divergence to $F(g)\chi_0$, with $\chi_0$ a fixed unit-integral bump in $\{\delta>0\}$, or to zero for pure flux-free inputs. The correction uses the zero-trace right inverse of divergence on the mean-free discrepancy. This constructs a bounded lift $X_0\to Y$.

Let $B_{a,h}$ denote the symmetric form given on real fields by
\[
 B_{a,h}(u,u)=\int_\Om a(2|e(u)|^2-|\dv u|^2)\,\dd x+
 \int_{\delta>0}h|\dv u|^2/\delta\,\dd x .
\]
Use body stiffness $\cB=B_{\mu,k}$, mass $\cM(u,w)=\int w^\T R u$, and damping
\begin{equation}\label{eq:damp}
 \cD(u,w)=B_{\eta,l}(u,w)+\int_\Om w^\T(Cu-(P\cdot\grad)u)\,\dd x,\qquad
 \Rea\cD(u,\bar u)\ge c\norm{u}_Y^2,\quad c>0 .
\end{equation}
The last inequality is an extra hypothesis. All forms are bounded on $Y$ and $\cB,\cM$ are nonnegative. Indeed the deviatoric and weighted divergence coefficients are $2a$ and $h-\delta a/3$. For damping these are uniformly positive, so Korn's inequality on the clamped complement suffices for the strain part. Divergence-free $P$ tangent on the disk contributes zero real part. In general the contribution is
$\tfrac12\int_\Om(\dv P)|u|^2-\tfrac12\int_\Ga(P\cdot\nu)|J_0u|^2$.

At $s>0$ the ordered form $\cB+s\cD+s^2\cM$ with prescribed trace gives exactly the bare map of \eqref{eq:law}. To check this, a mixed solution belongs to $Y$ since $\dv u=\delta\beta/(k+sl)$. Against tests in $Y$ the pressure term becomes the weighted term on $\{\delta>0\}$ and vanishes on the remaining set. For zero trace, coercivity forces the vector null field to vanish, and momentum and the constraint leave only the stated pressure freedom. Thus regularity holds and the mixed solution exists by Section~\ref{sec:forward}. Uniqueness on the graph and testing with a lift identify the boundary form. This argument requires no minimization for a nonsymmetric body.

\subsection{Apparatus and statement}
Add a single independent scalar oscillator field $q\in L^2(\Ga,\dd S)$ with unit stiffness, damping and mass per area. Extend the three body forms by these diagonal identity forms on $\mathcal Y=Y\oplus L^2(\Ga)$, denoting the extensions by tildes. Use
\[
 J(u,q)=(J_0u,q),\qquad W(u,q)=\int_\Ga w q\,\dd S ,
\]
where $w$ is an unknown real smooth gain on the closed disk, positive throughout the interior. From zero past apply $W^*p(t)$ for known real $0\ne p\in C_c^\infty(0,T_0)$ and record $W(u(t),q(t))$. A spring $\kappa I$, $\kappa>0$, acts on $J$, together with causal convolution on its velocity. In displacement variables the Laplace pencil is
\begin{equation}\label{eq:pencil}
 Q_L(s)=\widetilde{\cB}+s\widetilde{\cD}+s^2\widetilde{\cM}
 +J^*(\kappa I+s\widehat K_L(s))J .
\end{equation}
We use real transposes complexified in the holomorphic formulas. Let $E_{ab}$ send coordinate $b$ to $a$ in the port $(1,2,3,q)$. Take the following 24 matrix fields $H_j$, in any fixed known order,
\begin{equation}\label{eq:masks}
 \begin{array}{ll}
 x^\gamma E_{qq}, & |\gamma|\le2,\\
 x^\gamma E_{iq},\ x^\gamma E_{qi}, & |\gamma|\le1,\quad i=1,2,3 .
 \end{array}
\end{equation}
Here $\gamma$ is a two-dimensional nonnegative multi-index. With $p_j$ the first 24 primes, let $\alpha_j=\sqrt{p_j}/20$. They belong to $(0,1/2)$ and are rationally independent together with one. Indeed the prime square classes are independent by valuations, so the multiquadratic sign changes isolate each coefficient. Choose a smooth $0\le\chi_L(t)=\chi_*(t/L)\le1$, one up to $L$ and zero from $2L$ on. Use
\begin{equation}\label{eq:imp}
 K_L(t,x)=\chi_L(t)\left(e^{-t}I_4+
 \varepsilon\sum_{j=1}^{24} H_j(x)t^{-1-\alpha_j} e^{-1/t}\cos t\right)
 \quad(t>0).
\end{equation}
The right limits define smooth bounded kernels on the closed nonnegative axis. They have no impulse.

\begin{theorem}[One scalar time series]\label{th:device}
Use the same hardware, disk chart, pulse and time origin for both bodies, with all fields initially at rest and zero past history. Fix any nonempty bounded open interval $I\subset(T_0,\infty)$. For $L>\sup I$ sufficiently large and $\varepsilon>0$ sufficiently small, chosen independently of the body, \eqref{eq:imp} is passive in the work sense. Under \eqref{eq:admissible} and \eqref{eq:damp}, two exact records coincide on $I$ if and only if the gains coincide and the ordered bare disk maps, including their input spaces, coincide at every positive real rate. Thus the record determines precisely the material class in Theorem~\ref{th:rates} with patch $\Ga$.
\end{theorem}

The same gain $w$ enters the drive and the reading within a candidate. Different candidates may initially have different gains. There is one fixed choice of loads and one pulse. The independent variations used in the proof are recovered as analytic coefficients. Finite memory duration here still requires a continuous history. Single-excitation results with a spatially resolved observation include Li and Zhang \cite[\S4]{lizhang}. For post-excitation continuation and an entire error from missing times see Janno and Kian \cite[Lemma 2.2 and \S\S3--4]{jk} and Cen et al.\ \cite[\S4.1]{cen}. Janno \cite[Theorem 2, \S5.2]{janno} uses irrational rotation to separate a variable in a fractional problem. Here the load supplies a finite family of independent fractional exponents, and a directed return through the body separates two spatial arguments. Related one-port measurements with auxiliary circuits occur in Lin and Chu \cite{port}.

\subsection{Passivity, causality and the missing early data}
Write $K_\infty$ for the auxiliary kernel without cutoff. For each perturbation $h(t)=\chi_L(t)t^{-1-\alpha}e^{-1/t}\cos t$,
\[
 |\widehat h(\ii\omega)|\le
 \frac{\norm{h}_1+\norm{h''}_1}{1+\omega^2}
\]
by two integrations by parts since $h(0)=h'(0)=0$. These norms are bounded uniformly for $L\ge1$ including $L=\infty$. The cutoff error in $e^{-t}$ satisfies the same bound with numerator tending to zero. The real part of $(1+\ii\omega)^{-1}$ is $(1+\omega^2)^{-1}$. Choose $L$ and then $\varepsilon$ so the sum of the error constants, using the sup operator norms of the $H_j$, is below $1/2$. Thus the Hermitian part of either impedance is bounded below by $I_4/[2(1+\omega^2)]$. The same estimate holds when a common factor in $[0,1]$ attenuates all perturbations. Plancherel applied to velocities stopped at any time gives nonnegative integrated work, by causality. Bounded harmonic extension on the half-plane applied to each constant complex vector gives accretivity for $\Rea s>0$.

Consequently $Q_L(s)/s$ is coercive on $\mathcal Y$ there by \eqref{eq:damp} and positivity of the other forms. The inverse is holomorphic, of norm at most $C/|s|$ from $\mathcal Y^*$ to $\mathcal Y$, for both kernels. Laplace inversion on a positive vertical line defines the causal displacement with transform $Q_L^{-1} W^*\widehat p$. Indeed integration by parts gives for every $N$
\[
 |\widehat p(s)|\le C_N(1+|s|)^{-N} e^{T_0\max(0,-\Rea s)} .
\]
Thus inversion and time differentiation converge, shifting right gives zero for negative times, and the equation and uniqueness in the exponentially weighted causal class follow by the transform. The kernel difference starts at $L$ and is integrable. The resolvent identity gives
$\norm{Q_L^{-1}-Q_\infty^{-1}}\le C e^{-L\Rea s}/|s|$.
Shifting right after multiplying by the pulse transform proves equality for $t<L$ within each candidate.

Only the uncut experiment needs an analytic tail. Put
\[
 P_\alpha(\lambda)=\int_0^\infty e^{-\lambda t-1/t}t^{-1-\alpha}\,\dd t .
\]
Rotating the ray to angle $-\arg\lambda/2$ extends it to the slit plane. Nearby fixed rays agree by contour deformation, and on closed subsectors the integrand in radial coordinates is bounded by $r^{-1-\alpha}\exp(-c/r-c|\lambda|r)$. Hence $P_\alpha=o(1)$ there at infinity. The uncut perturbation transform is $\tfrac12(P_\alpha(s-\ii)+P_\alpha(s+\ii))$. Thus $\widehat K_\infty=o(1)$ uniformly at infinity in a sector $|\arg s|\le\pi/2+\theta/2$ for small $\theta>0$.

In the upper and lower halves of that sector rotate $Q_\infty(s)/s$ by $e^{\mp\ii\theta}$ respectively. Boundedness of the damping form allows $\theta$ small enough to keep at least half its real lower bound. The rotated mass term is accretive, and the spring and stiffness divided by $s$ and the impedance are small at infinity. The uncut inverse therefore continues with the same order bound there for large $|s|$. Deform the two tails of the vertical inversion line to rays at angles $\pm(\pi/2+\theta/2)$, retaining a bounded middle path in the regular set. For real $t>T_0$ the closing arcs vanish by pulse decay. The ray integrals converge normally for complex times with $\Rea t>T_0$ and $|\operatorname{Im} t|<(\Rea t-T_0)\tan(\theta/2)$. The uncut records are analytic after the pulse. Equality on $I$ forces their difference to be supported in $[0,T_0]$, with entire transform $E(s)$. No continuation in time of the physically truncated record is required.

\subsection{Recovering independent load derivatives}
Integration by parts with $(t^2t^{-1-\alpha}e^{-1/t})'=(1+(1-\alpha)t)t^{-1-\alpha}e^{-1/t}$ yields
$\lambda P_\alpha''+(1-\alpha)P_\alpha'-P_\alpha=0$.
At zero the independent series have exponents $b=0,\alpha$ and successive coefficient ratios $1/[(k+b)(k+b-\alpha)]$, $k\ge1$. They converge, so $P_\alpha=A+\lambda^\alpha B$ with holomorphic factors. Moreover
\[
 \lim_{x\downarrow0}\frac{P_\alpha(x)-P_\alpha(0)}{x^\alpha}
 =\int_0^\infty(e^{-y}-1)y^{-1-\alpha}\,\dd y<0
\]
by the substitution $y=xt$ and dominated convergence. Thus $B(0)\ne0$.

Replace the displacement load $s\widehat K_\infty$ by $sI/(1+s)+\sum_j z_j H_j$, and call the difference of the two scalar transfers $WQ^{-1}W^*$ with these free loads $F(s,z)$. The physical $z_j$ near $s=\ii+x$ are $a_j(x)+b_j(x)x^{\alpha_j}$, with holomorphic $a_j,b_j$ and $b_j(0)\ne0$. At $s=\ii$ the full segment from $a(0)$ to $0$ is regular by the attenuated impedance estimate and damping applied to the divided pencil. There is a joint complex neighborhood of regularity by openness and compactness. In particular for small positive $x$
\begin{equation}\label{eq:entire}
 E(\ii+x)=\widehat p(\ii+x)
 F\big(\ii+x,(a_j(x)+b_j(x)x^{\alpha_j})_j\big).
\end{equation}
Expand the right side first in independent variables replacing $x^{\alpha_j}$ and in $x$. The exponents $k+n\cdot\alpha$, $k\ge0$, $n\in\mathbb N_0^{24}$, are distinct and locally finite. The series converges absolutely at a fixed small positive argument by holomorphy on a polydisk. Subtract the ordinary Taylor series of $E$ and successively divide by the least power and pass to zero, using that absolute convergence for domination. All coefficients with $n\ne0$ vanish. Since $\widehat p$ is not the zero germ and the affine change of load variables is invertible, $F$ is locally independent of $z$ near $(\ii,a(0))$.

Continue its load derivatives through the regular neighborhood of the segment to $(\ii,0)$. At zero free loads the pencil is regular throughout the open right half-plane. Thus for every positive real $s$ all nonconstant Taylor coefficients of the two transfers in the free variables at zero agree. The possible constant difference will not enter the reconstruction. In particular \eqref{eq:entire} has used a branch of the auxiliary transform only. The compactly supported physical kernels have entire transforms.

\subsection{Recovering both arguments of the map}
Fix $s>0$ and set
\begin{equation}\label{eq:T}
 b_0=\kappa+s/(1+s),\qquad h_0=1+s+s^2+b_0,\qquad
 T=J_0(\cB+s\cD+s^2\cM+b_0 J_0^*J_0)^{-1}J_0^* .
\end{equation}
With the off-diagonal loads zero the response at oscillator diagonal $h$ is $\int_\Ga w^2/h\,\dd S$. Vary $h$ affinely in $1,x_1,x_2$ near $h_0$. Nonconstant derivatives give all polynomial moments of $w^2$, including its constant moment by varying the constant coefficient. Polynomial density on the compact disk gives $w^2$ and positivity gives $w$.
At zero free loads the body and oscillator decouple. Thus the
constant coefficient of the transfer at this $s$ is now known as
$h_0^{-1}\int_\Ga w^2\,\dd S$. In any case it drops out of the
mixed coefficient below.

Take independent affine functions $H,K$ near one and set the diagonal and the two coupling blocks to
\[
 h=h_0HK,\qquad A_{\mathrm{body}\,q}=uK e_i,\qquad
 A_{q\,\mathrm{body}}=vH e_j^\T .
\]
These are evaluations of the recovered germ since $h-h_0$ has degree at most two and each arrow is affine. With unit transformed input let $g$ be the body trace. The two equations and the coefficient they give are
\begin{equation}\label{eq:ordered}
 g=-u T(K e_i q),\qquad h q+vH e_j^\T g=w,\qquad
 [uv]\int_\Ga wq\,\dd S=h_0^{-2}\dual{e_j w/K}{T(e_i w/H)}_Z .
\end{equation}
Indeed start with $q=w/h$, pass through $T$ once and substitute in the second equation. The reverse path cannot start at the driven coordinate. Figure~\ref{fig:device} displays the two cancellations. Differentiating the two denominators independently supplies arbitrary monomials in the respective arguments. If an $L^2$ function annihilates all polynomials times $w$, its product with $w$ defines a finite measure annihilating all continuous functions, so it vanishes almost everywhere. Thus we know the bounded ordered operator $T$ on $Z$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,box/.style={draw=ink,thick,rounded corners=3pt,minimum width=3.3cm,minimum height=1.22cm,align=center,fill=ink!4}]
\node[box] (q) at (0,0) {one scalar field $q$\\diagonal $h_0HK$};
\node[box] (b) at (8.3,0) {body response $T$\\three trace components};
\draw[sea,very thick,->] (q.19) to[bend left=26] node[above,align=center] {outward load $uK e_i$\\input weight $w/H$} (b.161);
\draw[rust,very thick,->] (b.199) to[bend left=26] node[below,align=center] {return load $vH e_j^\T$\\test weight $w/K$} (q.-19);
\draw[ink,thick,->] (-3.65,.32)--node[above] {$w\,p(t)$} (-1.65,.32);
\draw[ink,thick,->] (-1.65,-.32)--node[below] {$\int wq\,\dd S$} (-3.65,-.32);
\end{tikzpicture}
\caption{The coefficient of $uv$ makes one ordered passage through the body. Each arrow cancels one factor of the oscillator diagonal. The variations in $H,K,u,v$ are taken in the load variables of the transfer function at fixed $s$. They require no additional experiments.}\label{fig:device}
\end{figure}

Finally let $A:X_0\to X_0^*$ be the bare ordered Dirichlet form. For trace $g$, denote the body solution by $u_g$. A bounded lift followed by solution on $\ker J_0$ gives $\norm{u_g}_Y\le C_s\norm g_X$. Testing with the solution itself gives
\[
 \Rea\dual{Ag}{\bar g}\ge cs\norm{u_g}_Y^2\ge c_s\norm g_X^2 .
\]
Testing against an arbitrary bounded lift gives boundedness. Hence $A+b_0 I$ is an isomorphism, where $I$ denotes the $L^2$ pairing. For forces $f\in Z$,
\[
 (A+b_0 I)Tf=f|_{X_0}.
\]
Restricted forces are dense in $X_0^*$ by injectivity of $X_0\hookrightarrow Z$ and duality. Thus the closure of $TZ$ in the \emph{known} $X$ is precisely $X_0$. Equivalently $\ker T$ in $Z$ is zero or the normal line since smooth flux-corrected tests are dense in the flux-free $L^2$ subspace. The displayed equation now gives $A$ on a dense set and hence everywhere. Conversely the same bare maps and gain give the same loaded scalar response at every positive rate by eliminating the body with its trace form in \eqref{eq:pencil}. Laplace uniqueness proves equality of the records. This completes Theorem~\ref{th:device}.

\subsection{Motion, reciprocity and spatial scope}
For $\delta=\mu=k=0$ the gauge is trivial and the record recovers $\eta,P,C,R$. With $R=\rho I$, $P=-\rho U$ and $C=\rho\grad U+D_0$ this gives the density, steady velocity and linear drag matrix. The velocity is the time derivative of displacement, so its pencil is obtained by division by $s$.

\begin{example}[Opposite rotations]\label{ex:rotation}
In a ball centered at zero take constant viscosity, density one and no drag or body force. With a nonzero real skew matrix $A$, $U_\pm=\pm Ax$ are steady flows with their respective boundary velocities. Their strains vanish and their convective accelerations are $A^2x$, balanced by $\beta=x^\T A^2x/2$ in \eqref{eq:body} with the steady convective term subtracted. Their incremental coefficients are $C_\pm=\pm A$, $P_\pm=\mp Ax$. Transport is skew by tangency and zero divergence, so \eqref{eq:damp} follows from Korn's inequality. The body pencils are transposes. For any reciprocal added load $S=S^t$ and matched drive and readout $W$,
\[
 W(Q+S)^{-1}W^*=W(Q^t+S)^{-1}W^*
\]
by scalar transposition wherever defined, also with reciprocal auxiliary blocks. All such readings coincide. The ordered maps differ already in the boundary drift test since $Ax$ cannot vanish on an open spherical patch. Theorem~\ref{th:device} distinguishes the two through incremental data alone. The prescribed steady boundary velocities would distinguish them if supplied separately.
\end{example}

The disk qualification is necessary. For example take $\delta=\eta=1$, $l=2$, $\mu=k=0$, $P=0$, $C=R=I$. Use a small smooth perturbation $f$ of one, equal to one near the disk and different from one on an unused open part of a larger patch. Apply \eqref{eq:allgauge} and replace $l$ by $2f^2$. Positivity and coercivity persist. The disk maps agree, but the larger patch detects a changed boundary shear. Finally the exact record assumption cannot in general be replaced by finitely many ordinary time samples. Vary scalar inertia about a positive constant by $N+1$ small independent interior bumps with $\mu=\eta=k=l=\delta=1$, $P=0$, $C=I$. The record at $N$ times depends continuously on the parameters by the common vertical-line bounds. Borsuk--Ulam on a small parameter sphere gives antipodes with identical samples. At $d_s=1$ there is no rescaling, so the complete responses differ.

\appendix
\section{Product continuation for scalar-principal systems}\label{app:cross}
We supply the arguments behind \eqref{eq:interp}--\eqref{eq:criterion}, following OpenAI \cite[\S\S3.1--3.3, especially (3.6)--(3.7)]{patch} and its scalar predecessor \cite{scalar}. We need existence at each positive separation. Quantitative constants through a sequence of shrinking cylinders are unnecessary.

\subsection{Single-variable weights}
Let $L$ have principal part $-\Delta_g I$ with smooth matrix lower terms. A real function $\theta$ is strict near a point if $\dd\theta\ne0$ and
\[
 \Hess_g\theta[e]+\Hess_g\theta[w]>0,\qquad
 e=\grad\theta/|\grad\theta|,\quad w\perp e,\quad |w|=1 .
\]
On a sufficiently small neighborhood and for compactly supported smooth $u$ one has for $\tau$ large
\begin{equation}\label{eq:carleman}
 \tau^3\norm{u}_2^2+\tau\norm{\grad u}_2^2
 \le C\norm{e^{\tau\theta}L e^{-\tau\theta}u}_2^2 .
\end{equation}
Indeed the Laplacian conjugate splits into symmetric and skew parts $A=-\Delta_g-\tau^2|\dd\theta|^2$ and $B=\tau(2\grad\theta\cdot\grad+\Delta_g\theta)$. Integrating twice gives the cross term
\[
 2\Rea(Au,Bu)=4\tau\int\Hess_g\theta(\grad u,\grad\bar u)
 +4\tau^3\int\Hess_g\theta[\grad\theta]|u|^2
 -\tau\int(\Delta_g^2\theta)|u|^2
\]
with Riemannian measure. Add $4\tau\Rea(Au,bu)$ for $b$ strictly between the negative minimum tangential Hessian and the normal Hessian. The tangential and cubic coefficients are now positive. Cross derivatives cost an arbitrarily small tangential fraction plus $C\tau\norm{\grad_e u}^2$, and $\norm{\grad_e u}^2\le C(\tau^{-2}\norm{Bu}^2+\norm u^2)$. The added term costs at most $\norm{Au}^2/2+C\tau^2\norm u^2$. This proves the estimate, also with smooth varying $b$ on a compact annulus with strict margins, since its derivatives cost lower terms. Summing over components absorbs the squared conjugated lower terms $O(\norm{\grad u}^2+\tau^2\norm u^2)$.

In Euclidean coordinates the weight $1/R$ at distance $R$ from a center has radial and tangential Hessian eigenvalues $2/R^3,-1/R^3$. Apply \eqref{eq:carleman} to a solution cut off on an annulus, with inner transition inside observation and outer transition inside the large domain. Interior estimates bound the first derivatives on the transitions by the corresponding $L^2$ norms on slightly wider sets. With inner maximum weight $1/R_i$, outer maximum $1/R_o$ and target minimum $1/R_t$, division by the target exponential gives two terms
$C e^{\tau(1/R_i-1/R_t)}\norm u_S+C e^{\tau(1/R_o-1/R_t)}\norm u_D$.
Balancing yields the exponent used in Section~\ref{sec:fixed}, with bounded optimal parameters covered by increasing $C$. Add the observed interior to cover the whole target ball. This proves open-set uniqueness by chains of overlapping balls and a positive interpolation exponent on compact connected chains by iteration. The argument works in the planar and product dimensions used above. For our conformal principal parts one can undo the scalar multiplier for uniqueness.

\subsection{Extension from a cross}
In the closed Hilbert space of first-factor $L^2(D_1)$ solutions diagonalize restriction squared to $S_1$. Restriction is injective by continuation and compact by interior estimates. An orthonormal basis $h_j$ is orthogonal on $S_1$ with norms $\mu_j>0$ decreasing faster than every inverse power. Indeed after an interior cutoff equal to one on $\bar S_1$, Fourier truncation in a box to frequencies $\le k$ gives rank $O(k^3)$ and error $O_N(k^{-N})$ for any $N$ by elliptic estimates. The min--max principle gives the assertion.

Expand the first arm in this basis with coefficients $b_j$ on $S_2$. Extend them to $D_2$ by contracting the second arm over $S_1$ against $\bar h_j/\mu_j^2$, which agrees by orthogonality. They solve the second equation and have norms at most $M,M/\mu_j$ on $S_2,D_2$ respectively, where $M$ bounds the two arm norms. By \eqref{eq:interp} the $j$th tensor on $O_1\times O_2$ has norm at most $CM\mu_j^{\alpha_1+\alpha_2-1}$, summable. The sum solves both equations and is smooth by the elliptic sum. On $S_1$ any component orthogonal to the closed span of the restrictions gives, by contraction, a second-factor solution zero on $S_2$ and hence zero throughout $D_2$. Thus the expansion also represents the second arm. On $O_1\times S_2$ and $S_1\times O_2$ the term bounds have positive exponents $\alpha_1$ and $\alpha_2$ respectively, proving agreement on the overlaps.

\subsection{Splitting the Hessian}
At a point of \eqref{eq:criterion} seek strict Hessians $P_i$ for the two partial covectors and a constant $C>0$ with
\begin{equation}\label{eq:split}
 Q+C\,\dd\Phi^{\otimes2}>P_1\oplus P_2 .
\end{equation}
Here strictness means $P_i[a_i]+P_i[v_i]>0$ for all the indicated $v_i$. By separation of the open sum of the positive definite cone and the two strict block cones, it suffices to test the left side against nonzero positive semidefinite tensors $D'$ whose diagonal blocks belong to the corresponding dual cones. These blocks are
$c_i a_i^{\otimes2}+S_i'$ with $c_i\ge0$, $S_i'\ge0$ tangential, $\tr S_i'=c_i|a_i|^2$. Indeed the dual is generated by the compact family $a_i^{\otimes2}+v_i^{\otimes2}$ by spectral decomposition and cone duality.

Normalize $\tr D'=1$. Compactness reduces strict positivity for large $C$ to the tests with $D'\dd\Phi=0$. View $D'$ as a covariance. The two normal coordinates measured by $\dd_i\Phi$ are then opposites, with common variance $c_1=c_2>0$, uncorrelated with both tangential parts by the diagonal block description. The normal covariance is $c_1(a_1,-a_2)^{\otimes2}$. For the remaining positive tangential covariance the two block traces are fixed. An extreme point has rank one, since on an image of rank $j\ge2$ a symmetric perturbation has $j(j+1)/2>2$ parameters and can preserve both traces in both signs. The rank-one tests are exactly \eqref{eq:criterion} times $c_1$. This proves \eqref{eq:split}.

Choose functions $\theta_i$ realizing these covectors and Hessians and vanishing at the point. In coordinates $(s_i,z_i)$ with $s_i=\theta_i$, Taylor's formula puts $s_1+s_2$ below $\Phi+C\Phi^2/2$ by a positive quadratic gap. The weights $\varphi(s_i)=s_i-\kappa s_i^2$ are still strict for small $\kappa>0$. Work in boxes $-h<s_i<h+4e_0$, $|z_i|<R_0$, with $h\ll R_0^2$ and $e_0\ll\kappa h^2$. Take cutoffs increasing from zero near the bottom between $-h+2e_0$ and $-h+3e_0$, decreasing near the top between $h+2e_0$ and $h+3e_0$, and changing laterally in $R_0/2<|z_i|<3R_0/4$. Observe compactly interior neighborhoods of the top and lateral derivative supports, with $s_i>h+e_0$ or $|z_i|>R_0/3$, and a small inner slice around $s_i=h+5e_0/4$. Both closed cross arms lie strictly on the positive side, by the top sum or the lateral gap.

Estimate \eqref{eq:carleman} applied to the cutoff solution gives interpolation on a smaller open tube from $-e_0$ through the inner slice. The bottom transition costs the full norm with weight at most $\varphi(-h+3e_0)$, and the other transitions the observed norm with weight at most $\varphi(h+3e_0)$. Interior derivative estimates use slightly larger neighborhoods. Balancing as above gives
\[
 \alpha_i=\frac{\varphi(-e_0)-\varphi(-h+3e_0)}
 {\varphi(h+3e_0)-\varphi(-h+3e_0)}>1/2
\]
by the limit $1/2+\kappa h/2$ as $e_0\downarrow0$. The cross construction gives the extension. Near the contact point one can raise $s_2$ to the observed slice while remaining on the positive side if starting there, since $\pa_{s_2}\Phi>0$. Uniqueness gives agreement, and the construction used only compact data strictly above the level.

\subsection{Gluing}
In level coordinates take the infimum of the levels reached from above with agreement on the upward closed seed. At every new point of that level the preceding construction uses data strictly above it. Shrink the resulting germs to boxes whose vertical intervals straddle the level. On every overlap component vertical segments reach common higher data, also on intersections with the seed by upward closure. Uniqueness for the sum identifies the germs. A finite covering gives positive width across the level, either contradicting minimality or including the bottom endpoint. This proves the cylinder assertion used twice in Section~\ref{sec:sweep}.

\section{The equal-metric product inequality}\label{app:estimate}
For completeness we derive \eqref{eq:product} for our smooth tests by the multipliers of C\^arstea, Feizmohammadi, Krupchyk and Uhlmann \cite[(3.12)--(3.14), (5.1)--(5.4)]{cfku}. Their estimate permits unequal metrics. Only the common metric and the two scalar Euclidean Laplacians enter here.

\subsection{Geometry at the center scale}
Use \eqref{eq:radius}--\eqref{eq:geometry} and abbreviate $\beta=\beta_*(y)$, $r=r(y)$, $\delta=r\beta$, $\eta=\ell r\sqrt\beta$, $k=k_*=5/2$, $W=\ell^k$ in this appendix. These are local weights. In the metric $h=r(\cdot)^{-2}g$ the conformal curvature formula on a plane $P$ gives
\[
 r^{-2}\sec_h(P)=\sec_g(P)+\tr_P\Hess_g f-|\pi_{P^\perp}\grad_g f|^2\le-c\beta
\]
at the center, and $|\sec_h|\le C\delta^2$. On a $g$-ball of radius $c_0/\beta$ about $y$, for small fixed $c_0$, the values of $\beta_*,r(\cdot)$ are comparable to their center values by \eqref{eq:geometry} applied first to $1/\beta_*$ and then to $f$. In coordinates scaled by $1/\beta$ the metric $\delta^2 h$ is uniformly elliptic with bounded derivatives of each fixed order. It therefore has a uniform normal neighborhood there by the geodesic equation and the inverse function theorem. On $D<4z$ the scaled distance is $o(1)$, since $z\beta=o(1)$. A path exiting the normal neighborhood has greater length than the short geodesic. Comparison with $g$ along that geodesic and along the $g$-geodesic gives $\ell=(1+o(1))D/r$, by the variation $O(z\beta)$ of $\log r$. Normal coordinates then give at either endpoint
\[
 \Delta_{h,i}\ell=2/\ell+O(\ell\delta^2),\qquad
 \Hess_{h,x}(\ell^2/2)=h+O((\ell\delta)^2)
\]
in metric norms. In particular $\sup\eta=o(1)$ and $\sup\ell^2\delta^2/\eta=\sup\ell r\beta^{3/2}=o(1)$.

Identify tangent vectors by parallel translation, and use $\perp$ for projection perpendicular to the geodesic. For endpoint vectors $(p,-q)$ the second variation of length gives
\begin{equation}\label{eq:hess}
 \ell\Hess_{h\oplus h}\ell[(p,-q)]
 \ge c\left(|p^\perp+q^\perp|^2+\eta^2(|p^\perp|^2+|q^\perp|^2)\right).
\end{equation}
Indeed in a parallel frame the index form on the perpendicular Jacobi field $J$ over unit time bounds $\int_0^1(|J'|^2+c\eta^2|J|^2)$ by the curvature inequality along the segment. The derivative controls the squared endpoint difference, and the one-dimensional trace inequality controls both endpoint norms times $\eta^2$ since $\eta\le1$.

\subsection{Two multipliers}
For real smooth $u$ with the support conditions of \eqref{eq:product} put $p=\grad_{h,x}u$, $q=\grad_{h,y}u$ and integrate over $\mathcal O_\sigma$ with $\dd\mu=\dd V_h(x)\dd V_h(y)$. Define
\[
 N^2=\int\frac W{\ell^2}(|p+q|^2+\eta^2(|p|^2+|q|^2))\,\dd\mu,\qquad
 F^2=\int W(|\Delta_{h,x}u|^2+|\Delta_{h,y}u|^2)\,\dd\mu .
\]
Let $A=h_x^{-1}\oplus(-h_y^{-1})$, $X=A\dd\ell$, $P'=\Delta_{h,x}-\Delta_{h,y}$ and $w=\ell^{k-1}$. Then $A$ is parallel, $X\ell=0$ and $Xu$ is the longitudinal component of $p+q$ up to sign. Integration by parts gives
\begin{align*}
 -2\int w(Xu)P'u\,\dd\mu
 &=2\int_{\ell=1}w|Xu|^2\,\frac{\dd S}{|\dd\ell|}
 +\int\frac W{\ell^2}\left(2(k-1)|Xu|^2+2\ell\Hess\ell[(p,-q)]\right)\,\dd\mu\\
 &\quad-\int\frac W\ell(\dv X)(|p|^2-|q|^2)\,\dd\mu .
\end{align*}
The outward conormal is $-\dd\ell/|\dd\ell|$. The derivative of the gradient uses $2\Hess u(X,A\dd u)=X(A(\dd u,\dd u))$ and has no boundary flux by tangency. The divergence term costs $o(1)N^2$ since
$\ell|\dv X|\le C\ell^2\delta^2=o(\eta)$ and
$\big||p|^2-|q|^2\big|\le|p+q|(|p|+|q|)$.
By \eqref{eq:hess} and Cauchy's inequality,
\begin{equation}\label{eq:transverse}
 \int (W/\ell^2)(|p+q|^2+\eta^2|p^\perp|^2)\,\dd\mu
 \le C NF+o(1)N^2 .
\end{equation}

For fixed $y$ take $Y_1=(W-1)\grad_{h,x}(\ell^2/2)$, zero at the inner face. In $-2\int (Y_1u)\Delta_{h,x}u\,\dd V_h(x)$ the interior form after integration by parts is $(2\sym\grad Y_1-(\dv Y_1)h)(p,p)$, equal to
\[
 ((k-1)W+1)|p|^2-2kW|p^\perp|^2+O(W(\ell\delta)^2)|p|^2 .
\]
Multiply by $r^2\beta$ before integrating in $y$. The left side costs at most $2\sup\eta\,NF$ by $|Y_1|\le W\ell$. Since $k>1$, this controls the missing radial part of $p$ by \eqref{eq:transverse}. Now $|q|^2\le2|p+q|^2+2|p|^2$ gives $N\le CF$. Finally
$\dv_{h,x}(W\grad_{h,x}\log\ell)=(k+1+O((\ell\delta)^2))W/\ell^2$.
Its inner flux is negative. Multiply by $r^2\beta|u|^2$, integrate and use Cauchy's inequality to get
\begin{equation}\label{eq:hardy}
 \int W r^2\beta\big(|p|^2+|q|^2+\ell^{-2}|u|^2\big)\,\dd\mu\le C F^2 .
\end{equation}
This accounts for the absence of a vanishing condition at $\ell=1$.

\subsection{Returning to the flat Laplacians}
Write $S_0(x)=e^{\epsilon x_3}r(x)$, $b=\log S_0$, $a=1/2$. Since $h=S_0^{-2}I$, in either variable
\[
 S_0^{a+2}(-\Delta)S_0^{-a}=-\Delta_h+
 S_0^2(a\Delta b-a^2|\pa b|^2).
\]
The potential is $O(r^2\beta^2)$ at both endpoints, so its squared cost relative to the last term in \eqref{eq:hardy} is $O(\ell^2r^2\beta^3)=o(1)$. Absorb it to replace the Laplacians on the right by these conjugates. Take $u=(S_0(x)S_0(y))^a V$. The factor $r^6$ up to constants on the right cancels the volume density comparable to $r^{-6}$. On the left the coefficients become comparable to $\beta$ on coordinate derivatives and $\beta D^{-2}$ on values. Differentiating the conjugating factors costs $C\beta^3|V|^2$, absorbed since $D\beta=o(1)$. This proves \eqref{eq:product}, also for complex fields by splitting into real and imaginary parts.

\section*{Contributions and verification}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{23}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Imanuvilov et~al.(2012)Imanuvilov, Uhlmann, and Yamamoto]{iuy}
Oleg~Yu. Imanuvilov, Gunther Uhlmann, and Masahiro Yamamoto.
\newblock On reconstruction of {Lam\'e} coefficients from partial {Cauchy} data
  in three dimensions.
\newblock \href{https://arxiv.org/abs/1205.4436v1}{arXiv:1205.4436v1}, 2012.

\bibitem[{OpenAI}(2026{\natexlab{a}})]{elastic}
{OpenAI}.
\newblock Global uniqueness for the smooth isotropic elasticity inverse
  problem.
\newblock
  \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Global-Uniqueness-for-the-Smooth-Isotropic-Elasticity-Inverse-Problem-September-24-2026/article.pdf}{Preprint,
  24 September}, 2026{\natexlab{a}}.

\bibitem[Diao and Durdiev(2026)]{dd}
Huaian Diao and Umidjon Durdiev.
\newblock Unique determination of the {Lam\'e} parameters in three dimensions.
\newblock \href{https://arxiv.org/abs/2610.14741v1}{arXiv:2610.14741v1}, 10
  October, 2026.

\bibitem[Lin et~al.(2026)Lin, Lin, Liu, and Nakamura]{lin}
Ching-Lung Lin, Yi-Hsuan Lin, Hongyu Liu, and Gen Nakamura.
\newblock Reconstructing the {Lam\'e} moduli in three-dimensional isotropic
  elasticity.
\newblock \href{https://arxiv.org/abs/2612.29064v1}{arXiv:2612.29064v1}, 2026.

\bibitem[Heck et~al.(2007)Heck, Li, and Wang]{hlw}
H.~Heck, X.~Li, and J.-N. Wang.
\newblock Identification of viscosity in an incompressible fluid.
\newblock \emph{Indiana Univ. Math. J.}, 56\penalty0 (5):\penalty0 2489--2510,
  2007.
\newblock \doi{10.1512/iumj.2007.56.3037}.

\bibitem[Liu(2020)]{liu}
Genqian Liu.
\newblock Determining the viscosity from the boundary information for
  incompressible fluid.
\newblock \href{https://arxiv.org/abs/2006.04310v1}{arXiv:2006.04310v1}, 2020.

\bibitem[Weck(1969)]{weck}
Norbert Weck.
\newblock {Au{\ss}enraumaufgaben in der Theorie station\"arer Schwingungen
  inhomogener elastischer K\"orper}.
\newblock \emph{Math. Z.}, 111:\penalty0 387--398, 1969.

\bibitem[{OpenAI}(2026{\natexlab{b}})]{scalar}
{OpenAI}.
\newblock Smooth anisotropic uniqueness in the {Calder\'on} problem from one
  boundary patch.
\newblock
  \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Smooth-Anisotropic-Uniqueness-in-the-Calderon-Problem-from-One-Boundary-Patch-September-24-2026/paper.pdf}{Preprint,
  24 September}, 2026{\natexlab{b}}.

\bibitem[{OpenAI}(2026{\natexlab{c}})]{patch}
{OpenAI}.
\newblock Determination of a metric and a unitary connection from one boundary
  patch.
\newblock
  \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Determination-of-a-metric-and-a-unitary-connection-from-one-boundary-patch-October-5-2026/paper.pdf}{Preprint,
  5 October}, 2026{\natexlab{c}}.

\bibitem[C{\^a}rstea et~al.(2026)C{\^a}rstea, Feizmohammadi, Krupchyk, and
  Uhlmann]{cfku}
C{\u a}t{\u a}lin~I. C{\^a}rstea, Ali Feizmohammadi, Katya Krupchyk, and
  Gunther Uhlmann.
\newblock The anisotropic {Calder\'on} problem and its linearizations from
  local boundary measurements.
\newblock \href{https://arxiv.org/abs/2612.32591v1}{arXiv:2612.32591v1}, 19
  December, 2026.

\bibitem[Galdi(2011)]{galdi}
Giovanni~P. Galdi.
\newblock \emph{An Introduction to the Mathematical Theory of the
  {Navier--Stokes} Equations. {Steady-State} Problems}.
\newblock Springer, New York, second edition, 2011.
\newblock \doi{10.1007/978-0-387-09620-9}.

\bibitem[Lin and Nakamura(2017)]{ln}
Yi-Hsuan Lin and Gen Nakamura.
\newblock Boundary determination of the {Lam\'e} moduli for the isotropic
  elasticity system.
\newblock \href{https://arxiv.org/abs/1708.00591v1}{arXiv:1708.00591v1}, 2017.

\bibitem[Agmon et~al.(1964)Agmon, Douglis, and Nirenberg]{adn}
Shmuel Agmon, Avron Douglis, and Louis Nirenberg.
\newblock Estimates near the boundary for solutions of elliptic partial
  differential equations satisfying general boundary conditions {II}.
\newblock \emph{Comm. Pure Appl. Math.}, 17:\penalty0 35--92, 1964.
\newblock \doi{10.1002/cpa.3160170104}.

\bibitem[Barcel{\'o} et~al.(2018)Barcel{\'o}, Folch-Gabayet, P{\'e}rez-Esteva,
  Ruiz, and Vilela]{barcelo}
J.~A. Barcel{\'o}, M.~Folch-Gabayet, S.~P{\'e}rez-Esteva, A.~Ruiz, and M.~C.
  Vilela.
\newblock Uniqueness for inverse elastic medium problems.
\newblock \emph{SIAM J. Math. Anal.}, 50\penalty0 (4):\penalty0 3939--3962,
  2018.
\newblock \doi{10.1137/17M1138315}.

\bibitem[Diao et~al.(2026)Diao, Dong, Durdiev, and Zhou]{dddz}
Huaian Diao, Yang Dong, Umidjon Durdiev, and Weisheng Zhou.
\newblock Fixed-frequency and finite-time uniqueness in three-dimensional
  isotropic elasticity.
\newblock \href{https://arxiv.org/abs/2611.07642v2}{arXiv:2611.07642v2}, 2026.

\bibitem[Beretta et~al.(2014)Beretta, de~Hoop, Francini, Vessella, and
  Zhai]{beretta}
Elena Beretta, Maarten~V. de~Hoop, Elisa Francini, Sergio Vessella, and Jian
  Zhai.
\newblock Uniqueness and {Lipschitz} stability of an inverse boundary value
  problem for time-harmonic elastic waves.
\newblock \href{https://arxiv.org/abs/1412.3465v1}{arXiv:1412.3465v1}, 2014.

\bibitem[Qiu et~al.(2026)Qiu, Fu, Ye, and Zhou]{qiu}
Dong Qiu, Song-Ren Fu, Yeqiong Ye, and Ting Zhou.
\newblock Simultaneous recovery of elastic and viscous coefficients in a
  {Kelvin--Voigt} equation.
\newblock \href{https://arxiv.org/abs/2611.18242v1}{arXiv:2611.18242v1}, 2026.

\bibitem[Bauer et~al.(2016)Bauer, Neff, Pauly, and Starke]{korn}
Sebastian Bauer, Patrizio Neff, Dirk Pauly, and Gerhard Starke.
\newblock {Dev-Div}- and {DevSym-DevCurl}-inequalities for incompatible square
  tensor fields with mixed boundary conditions.
\newblock \emph{ESAIM Control Optim. Calc. Var.}, 22\penalty0 (1):\penalty0
  112--133, 2016.
\newblock \doi{10.1051/cocv/2014068}.

\bibitem[Li and Zhang(2023)]{lizhang}
Li~Li and Yang Zhang.
\newblock On inverse problems for a strongly damped wave equation on compact
  manifolds.
\newblock \href{https://arxiv.org/abs/2309.16182v1}{arXiv:2309.16182v1}, 2023.

\bibitem[Janno and Kian(2022)]{jk}
Jaan Janno and Yavar Kian.
\newblock Inverse source problem with a posteriori boundary measurement for
  fractional diffusion equations.
\newblock \href{https://arxiv.org/abs/2207.06468v1}{arXiv:2207.06468v1}, 2022.

\bibitem[Cen et~al.(2024)Cen, Jin, Kian, Soccorsi, Zarouf, and Zhou]{cen}
Siyu Cen, Bangti Jin, Yavar Kian, Eric Soccorsi, Rachid Zarouf, and Zhi Zhou.
\newblock Inverse coefficient problem for one-dimensional subdiffusion with
  data on disjoint sets in time.
\newblock \href{https://arxiv.org/abs/2403.11599v1}{arXiv:2403.11599v1}, 2024.

\bibitem[Janno(2026)]{janno}
Jaan Janno.
\newblock Uniqueness of simultaneous reconstruction of general space- and
  time-dependent sources and initial states in fractional diffusion equations
  and systems from single boundary measurements.
\newblock \href{https://arxiv.org/abs/2604.25266v1}{arXiv:2604.25266v1}, 2026.

\bibitem[Lin and Chu(2015)]{port}
Yen-Chung Lin and Tah-Hsiung Chu.
\newblock Multiport scattering matrix determination from one-port measurements.
\newblock \emph{IEEE Trans. Microw. Theory Tech.}, 63\penalty0 (7):\penalty0
  2343--2352, 2015.
\newblock \doi{10.1109/TMTT.2015.2436400}.

\end{thebibliography}
\end{document}